%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A first moment criterion for Maxwell density jumps in hard-core fluids with competing interactions},pdfauthor={Ian D'Ambrosio}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Density jumps in hard-core fluids]{A first moment criterion for Maxwell density jumps in hard-core fluids with competing interactions}
\author{Ian D'Ambrosio}
\makeatletter
\let\amsauthors\@setauthors
\renewcommand{\@setauthors}{\amsauthors
  \begin{center}\small Nth Research Collective\end{center}}
\makeatother
\date{December 2026}
\begin{document}
\begin{abstract}
When does a Maxwell double tangent give a density jump at long but finite
range? Goel (2026) proved persistence for a class of finite-range
hard-core references under a quadratic separation condition that he
established at almost every supercritical strength.
We consider a hard core in dimension at least two, a finite-range Kac
attraction and a bounded, integrable, radially nonincreasing repulsion.
The double tangent is for the reference including this repulsion.
If the repulsion has finite first spatial moment, the jump persists at
every sufficiently large finite range. Both densities converge to the
contacts, without a curvature assumption. If the moment diverges, the
pressure is continuously differentiable in log activity at every finite
range and strength, even without a contact hypothesis.
The two proofs compare the cost of cutting a configuration with the
change in interaction energy across the cuts.
\end{abstract}
\maketitle

\section{Which double tangents persist?}

Two phases of different densities can lower their repulsive energy by
breaking into smaller regions. The price is the loss of attractive bonds
across the new interfaces. A pair at distance $t$ can cross a plane from
a layer of thickness proportional to $t$. This extra factor of distance
explains why the relevant integral is a first moment rather than the
total mass of the repulsion.

\subsection{Model}
In $\mathbb R^d$, $d\ge2$, consider the pair energy
\[
 W(x)=V(x)-\alpha R^{-d}J(x/R),\qquad V(x)=v(x)+w(|x|).
\]
The strength $\alpha$ and range $R$ are positive real numbers. The even,
measurable, finite-range potential $v$ is bounded below and equals
$+\infty$ for $|x|<a$, where $a>0$. We allow other positive singularities.
The function $w:[0,\infty)\to[0,\infty)$ is bounded and nonincreasing,
with $\int_0^\infty t^{d-1}w(t)\,dt<\infty$. The kernel $J$ is even,
bounded, nonnegative, compactly supported and Riemann integrable, with
integral one. Distances in physical space are Euclidean.

Write $p_R(\alpha,h)$ for the thermodynamic limit of the log grand
partition function per unit volume at log activity $h$. In a free cube
$Q$ the term for $n$ particles is
\[
 \frac{e^{hn}}{n!}\int_{Q^n}\exp\Bigl(-\sum_{i<j}W(x_i-x_j)\Bigr)\,dx_1\cdots dx_n .
\]
We take the thermodynamic limit before varying $R$. A jump means that
the one-sided field derivatives $\partial_h^-p_R$ and $\partial_h^+p_R$
differ. These are the two extreme equilibrium densities.

Let $r$ be the supremum of upper cube densities of point sets with
minimum distance $a$, in centers per unit volume. Let $f$ be the canonical
free energy of $V$, extended by infinity on unattainable densities in
$[0,r]$. Section~\ref{sec:thermo} gives the density-window definition
and proves the thermodynamic assertions used here. Define
\[
 M(\alpha,h)=\mathop{\rm argmax}_{0\le s\le r}
 \{hs+\alpha s^2/2-f(s)\},\qquad
 I=\int_0^\infty t^d w(t)\,dt .
\]
The points in $M$ are contacts of a lower supporting line of slope $h$
to $f(s)-\alpha s^2/2$. In particular, removing $w$ before computing
$f$ changes the question.

\begin{theorem}[First moment criterion]\label{th:criterion}
If $I=\infty$, then for every $\alpha,R>0$ the function
$p_R(\alpha,\cdot)$ belongs to $C^1(\mathbb R)$. At each field all
translation-invariant Gibbs measures have the same intensity.

If $I<\infty$, fix $\alpha>0$ and $h_*$ with
$M(\alpha,h_*)=\{a_-,a_+\}$, $a_-<a_+$. For every sufficiently large
real $R$ there is a jump at a field $h_R$ such that
\[
 h_R\longrightarrow h_*,\qquad
 \partial_h^-p_R(\alpha,h_R)\longrightarrow a_-,\qquad
 \partial_h^+p_R(\alpha,h_R)\longrightarrow a_+ .
\]
Translation-invariant, translation-ergodic Gibbs measures realize both
derivatives. The canonical free energy for $W$ is affine between them.
For any $R_j\to\infty$ and $h_j\to h_*$, every choice of translation-ergodic
equilibrium densities at $(\alpha,R_j,h_j)$ has distance tending to zero
from $\{a_-,a_+\}$.
\end{theorem}

Thus, given a double contact at the specified strength, three statements
are equivalent: $I<\infty$, persistence there as above, and existence of
a jump somewhere at some finite range at that strength. The last implies
the first by the all-field assertion. We do not assert a double contact at
every strength. We give no explicit range threshold. The dense phase can
be a crystal, and equality of intensities does not imply uniqueness of states.

For example, let $w(t)=(1+t)^{-d-1}\log^{-b}(e+t)$ for $b=1$ or $2$.
Both tails have finite mass. At infinity the first moment integrand is
asymptotic to $1/(t\log^b t)$. Substitution of $\log t$ gives divergence
for $b=1$ and convergence for $b=2$. Only in the second case does a
double tangent force a finite-range jump.

\subsection{Previous results}
Lebowitz and Penrose \cite{LP} derived the Maxwell convex envelope in
the infinite-range limit. The question here concerns each sufficiently
large finite range. We derive the limiting pressure again under our
hypotheses. For earlier variational principles see Georgii \cite{Georgii}
and Dereudre \cite{Dereudre}. We give the argument for stationarity under
grid translations and allow an infinite tail.

Lebowitz, Mazel and Presutti \cite{LMP} obtained continuum coexistence
with a four-body repulsion. He, Jauslin, Lebowitz and Peled \cite{HJLP}
treated a modified Kac pair potential. For hard spheres, a preprint
prompted by Qidong He \cite{Hex} gives low-temperature coexistence in
dimensions two and three under additional kernel assumptions.
SauersML \cite{Sauers} states a result for almost every supercritical
strength for hard spheres.

Goel \cite[Theorems 1.1--1.3]{Goel} proves persistence for a finite-range
reference bounded off the hard core when the excess above the tangent
controls squared distance to the two contacts. This includes convergence
of the endpoints and exclusion of intermediate ergodic densities.
He establishes the quadratic bound at almost every supercritical strength.
On a compact supercritical interval he obtains a common range threshold
after excluding a set of arbitrarily small measure.
Goel also gives the first-cover construction with independent copies and
the entropy comparison used below. We do not claim these ideas or the
overlapping persistence result as ours alone. We need an estimate that
works even when the ratio of excess to squared distance tends to zero.
We also have to treat singular cross-boundary costs and an infinite tail.

On the lattice, Biskup, Chayes and Kivelson \cite{BCK} studied the
destruction of spontaneous magnetization by competing power laws.
Kumar and Shukla \cite{GSI} give an
all-field lattice result and use asymptotic translation invariance of
normalized weights. In the continuum, the hard core prevents a direct
exchange of neighboring samples. We compare the repulsion before
clearing a boundary layer and the short interaction afterwards.
We found no earlier statement of the joint continuum criterion in the
works we examined. Our search was incomplete, particularly for older
papers available to us only through bibliographic records.

\subsection{Two uses of a cut}
Section~\ref{sec:thermo} expresses pressure as a maximum over stationary
laws on cells. In Section~\ref{sec:round} we resample large blocks
independently. A mixture of two densities then saves repulsive energy.
For infinite first moment the saving exceeds the cost of empty boundary
layers. This argument does not require a sign for each covariance.

For finite first moment we instead remove interfaces between regions
near different contacts. The difficulty is that a phase can occupy an
arbitrarily small fraction of space. Section~\ref{sec:sep} charges the
cost of filling the gaps to the boundary of the retained regions, with
no inverse power of their frequency. A tile with mean error $\delta$
can cost order $\delta^{1-1/d}$ per unit face area, while a suitable cut
costs only order $\delta$. This difference replaces quadratic separation.

Section~\ref{sec:particles} applies the estimate to cells of side $R$.
It excludes intermediate ergodic densities, which convergence of the
pressure alone cannot do. Section~\ref{sec:diagram} treats multiple
contacts, the coexistence line and a uniform cold regime.

\input{thermo.tex}
\input{rounding.tex}
\input{separation.tex}
\input{particles.tex}
\input{diagram.tex}

\section*{Acknowledgments}
This work received material assistance from Beyond, a research system
operated by Nth Research Collective. Beyond assisted with the literature
search, the development and checking of the proofs, and the text.
The author accepts full responsibility for the mathematical claims and
proofs. This preprint has not been peer reviewed.

\end{document}

%% file: thermo.tex
\section{Thermodynamics on a grid}\label{sec:thermo}

We collect the thermodynamic facts used below.  The canonical free energy
in this section is that of the reference potential $V=v+w$.  For the grid
variational principle we instead fix $\alpha,R>0$ and use the full potential
\[
 W(x)=V(x)-\alpha R^{-d}J(x/R).
\]
All constants in the grid argument can depend on these fixed parameters.
The proof first constructs the canonical free energy from free boxes.  It
then proves the grid variational principle, attainment, and the Gibbs
equivalence.  Finally, it relates the grid optimizers to continuum ergodic
states.  In particular, continuum ergodicity is never assumed to imply grid
ergodicity.

\subsection{Measurable versions and packing estimates}

We use Borel versions of the potentials.  To obtain one for $v$, replace
each rational level set by a Borel set equal to it outside a null set, and
reconstruct the function from its rational cuts.  Restore the lower bound,
the hard core, and the zero outside the stated range.  Taking the maximum
with the reflection makes the result even without changing it almost
everywhere.

For $J$ we use the upper regularization
\[
 J^*(x)=\inf_{t>0}\sup_{|x-y|<t}J(y).
\]
It is upper semicontinuous, even, nonnegative, bounded, and has the same
support bound as $J$.  On the interior of a rectangle in a Darboux
partition, its values lie between the infimum and supremum of $J$ there.
Thus the integral of $J^*-J$ is at most every Darboux gap, and $J^*=J$
almost everywhere.  To check Riemann integrability of $J^*$, enclose the
finitely many partition faces in strips of arbitrarily small total volume.
Away from those strips the original oscillation bounds apply.  Inside them
the uniform bound suffices.  Hence $J^*$ has integral one.  We retain the
name $J$ for this version.

At each fixed $R$, the exceptional set of displacements for the full
potential is null.  For a fixed locally finite exterior, the exceptional
positions of an interior point form a countable union of null sets.  The
same holds for internal pairs by integration in one coordinate.  Therefore
the free weights and the conditional kernels agree as measures before and
after this replacement.  Only pairs touching the region enter its kernel.
Every Gibbs law has finite restrictions absolutely continuous with respect
to the free configuration measure.  The same is true for a law of finite
Poisson entropy rate.  Exhaustion by countably many cubes shows that such
laws almost surely have no exceptional pair.  No exceptional set uniform
in $R$ is needed.

Write $B_L=[0,L)^d$.  Let $\nu$ be the unnormalized configuration measure
whose restriction to $n$ points is $dx_1\cdots dx_n/n!$.  Energies count
unordered pairs.  The hard core bounds the number of points in $B_L$ by
$r(L+a)^d$, by periodic repetition with gaps of width $a$.  Disjoint balls
of radius $a/2$ also show that a unit shell of integer inner radius $j$
contains at most $C(j+1)^{d-1}$ centers.  Consequently the negative part of
the energy is at most $Cn$ for $n$ centers.  The positive tail beyond
distance $b$ from any center is at most
\begin{equation}\label{eq:thermo-tail}
 \epsilon_b=C\sum_{j\ge\lfloor b\rfloor}(j+1)^{d-1}w(j)
 \longrightarrow 0.
\end{equation}
The convergence follows by comparison with the radial integral on
$[j-1,j]$ for $j\ge2$.  The finite-range attractive term in $W$ changes
the constants but not this tail estimate.  We choose $b$ larger than its
range whenever we apply the estimate to $W$.

\subsection{Canonical free energy}

Let $Z_L(n)$ be the free canonical weight in $B_L$ for $V$, and set
\begin{equation}\label{eq:thermo-f-def}
 -f(s)=\inf_{\delta>0}\limsup_{L\to\infty}
 \max_{|n/L^d-s|<\delta}L^{-d}\log Z_L(n),\qquad 0\le s\le r.
\end{equation}
An absent weight has logarithm $-\infty$.  Extend $f$ by $+\infty$ outside
$[0,r]$.  The free log weight is at most $Cn+L^d$, because
$\nu(B_L)=e^{L^d}$.  Inclusion of a half-size density window at each
sufficiently close point proves upper semicontinuity of $-f$.  Thus $f$ is
lower semicontinuous and bounded below.  The same definition bounds every
subsequential limiting log weight from above by $-f(s)$ when its densities
tend to $s$.

\begin{lemma}\label{lem:thermo-canonical}
The function $f$ is convex and $f(0)=0$.  At every $s$ with $f(s)<\infty$
there are free-box witnesses for all sufficiently large real side lengths,
with an empty boundary strip of any prescribed fixed width, densities tending
to $s$, and log weights per volume tending to $-f(s)$.  If $v$
is finite almost everywhere outside the core, then $f$ is finite on $[0,r)$.
For every sequence $n/L^d\to s$ with $0<s<r$ and $f$ finite in a
neighborhood of $s$,
\[
 L^{-d}\log Z_L(n)\longrightarrow-f(s).
\]
\end{lemma}

\begin{proof}
Fix a finite point $s$.  Choose $b\to\infty$ above the short range and any
prescribed strip width.  By the definition of $f$, choose a witness of side
$l\ge b^2$, density within $1/b$ of $s$, and log weight per volume at
least $-f(s)-1/b$.  Tile a large cube by copies separated by gaps of width
$b$, and keep an empty strip of width $b$ outside the array.  At fixed $b,l$
the occupied fraction tends to $(l/(l+b))^d$.  The free weights multiply:
the choices of which labeled particles enter each disjoint cell cancel the
factorials.  The cross energy is at most the total count times $\epsilon_b$.
The density error and the loss in log weight per volume therefore tend to
zero as $b\to\infty$.  Increase integer $b$ only after the bounds hold for
every larger $L$ with an additional error $1/b$.  This gives witnesses for
all large real $L$.  Filling two slabs in prescribed volume fractions with
two such arrays, separated by an empty gap, proves concavity of $-f$.

For $n/L^d\to0$, stability and the elementary factorial bound give
\[
 Z_L(n)\le e^{Cn}\frac{L^{dn}}{n!},\qquad
 \log(n!)\ge n\log n-n\quad(n>0).
\]
Thus the upper limiting log weight per volume is at most zero.  For the
lower bound, put one center in each of $n$ prescribed small cubes on a
lattice of fixed spacing greater than the short range plus twice the cube
diameter.  There are enough cubes for all large $L$.  The multinomial factor
cancels $1/n!$, and the shell estimate bounds the energy by $Cn$.  This
also covers $n=0$, and proves $f(0)=0$.

Suppose $v$ is finite almost everywhere outside the core and fix $s<r$.
Choose a packing with upper density greater than $s$.  Large pieces,
periodically repeated with gaps, retain density above $s$ along a
subsequence.  Slight dilation retains density above $s$ and makes all
separations strictly greater than $a$.  Take centers away from the faces
of a sufficiently large fixed cube, and allow independent small
displacements.  Their density remains above $s$ after fixed gaps are added.
Almost every displaced list has finite energy, by integrating one coordinate
of each pair.  Its free weight is positive.  Repeating this cube costs a
bounded tail energy per center, so $f$ is finite at a density above $s$.
Convexity and $f(0)=0$ give finiteness at $s$.

For the exact-count assertion, integrating one allowed insertion gives
\[
 nZ_L(n)\le L^d e^C Z_L(n-1).
\]
Choose all-size witnesses at $s+\delta$ and delete points until the target
count is reached.  For small fixed $\delta$, all intermediate counts are
at least $sL^d/2$ for large $L$.  The resulting loss per volume is at most
$C_s(\delta+o(1))$.  Let $\delta\downarrow0$, using continuity of a finite
convex function in the interior, which follows from its two bounding secant
slopes.  The upper bound follows from the definition of $f$.  No exact-count
assertion is made at a packing endpoint.
\end{proof}

Let $\Xi_L^V(h)=\sum_n e^{hn}Z_L(n)$.  The count list has polynomial size.
Taking its largest term and using the preceding witnesses gives
\begin{equation}\label{eq:thermo-reference-pressure}
 p^V(h)=\lim_{L\to\infty}L^{-d}\log\Xi_L^V(h)
       =\max_{0\le s\le r}\{hs-f(s)\}.
\end{equation}
Moreover $f(s)=\sup_h\{hs-p^V(h)\}$, including at the endpoints.  For
completeness, take $y<f(s)$ and the closest point of the closed epigraph of
$f$ to $(s,y)$.  It exists after restricting to a large ball.  Differentiating
along the segment to any other epigraph point gives strict separation.  The
separating vector has nonpositive vertical component.  If that component is
zero, subtract a sufficiently small positive vertical component.  The strict
separation remains valid because $f$ is bounded below.  Normalize the
vertical component to $-1$ and obtain $hs-p^V(h)>y$.

\subsection{The grid variational principle}

Fix a cell side $l>0$.  A grid law is stationary under $l\mathbb Z^d$.
Let $n_i$ be the count in cell $i$, and let $U_i$ be the energy within
that cell plus half its interactions with all other cells, for the full
potential $W$.  Work with laws satisfying the hard constraints.  The
negative parts of $U_i$ are bounded, while their positive expectations can
be infinite.  Put $\pi=e^{-l^d}\nu$ in one cell, and let $D$ denote
relative entropy.  For a stationary law $P$ set
\[
 \mathcal D_\pi(P)=\lim_{N\to\infty}\frac{D(P_{Q_N}\Vert\pi^{Q_N})}{|Q_N|},
\]
where $Q_N$ is a cube of $N^d$ grid sites.  This limit is the supremum of
the finite-cube ratios.  Indeed, relative entropy is superadditive over
disjoint sets against a product measure: the difference is mutual
information.  Tiling a large cube by fixed cubes and dropping the remainder
gives the lower bound.  The definition of the supremum gives the upper bound.

\begin{proposition}\label{prop:thermo-grid}
For every real $h$, the free pressure $p_R(\alpha,h)$ exists and
\begin{equation}\label{eq:thermo-grid-score}
 l^d p_R(\alpha,h)=\max_P\left\{
 l^d+hE_Pn_0-E_PU_0-\mathcal D_\pi(P)\right\}.
\end{equation}
The maximum is over admissible grid stationary laws.  Both one-sided
derivatives of $p_R$ are attained as densities $E_Pn_0/l^d$ of grid
ergodic maximizers.  A grid stationary law is a maximizer if and only if it
is a Gibbs law for $W$ and field $h$.
\end{proposition}

\begin{proof}
The packing, witness, and largest-summand arguments above also apply to
$W$: its negative part is finite range and bounded per center, while its
positive long tail is $w$.  They give existence of its free pressure, denoted
by $p_R(\alpha,h)$.

Let $G_Q$ be the free grand law on a finite grid cube $Q$, and let $H_Q$
be its internal energy.  For a law $P$ with finite score, absolute
continuity and admissibility give
\begin{equation}\label{eq:thermo-relative-identity}
 D(P_Q\Vert G_Q)=D(P_Q\Vert\pi^Q)-l^d|Q|-hE_Pn_Q
       +E_PH_Q+\log\Xi_Q(h).
\end{equation}
For a fixed cutoff $b$ above the short range, the expected cross energy at
distances at most $b$ is $O_b(|\partial Q|)$.  Each boundary site has a
finite expected absolute pair sum by stationarity, finite score, and the
bound on negative energy.  The remaining cross energy is at most
$C|Q|\epsilon_b$.  Hence $E_PH_Q/|Q|\to E_PU_0$.  Divide
\eqref{eq:thermo-relative-identity} by $|Q|$ and pass to the limit.  The
nonnegative left side gives the upper bound in
\eqref{eq:thermo-grid-score}.

For the reverse bound, put independent copies of $G_Q$ on grid cubes of
side $N$, separated by $g$ empty grid cells, where $gl>b$.  Average over
the $(N+g)^d$ possible grid offsets.  Cross energy costs at most
$C\epsilon_b$ per site.  The entropy per site is at most
\[
 \frac{D(G_Q\Vert\pi^Q)+((N+g)^d-N^d)l^d}{(N+g)^d}.
\]
To see this, sum divergence over independent periods, bound cut periods by
full periods using marginalization, and use convexity for the offset
average.  The finite-box divergence and mean absolute energy are finite:
the negative part is bounded, and $xe^{-x}$ is bounded for $x\ge0$.  The
score is at least $\log\Xi_Q(h)/(N+g)^d-C\epsilon_b$.  Let $N\to\infty$
at fixed $b,g$, then let $b\to\infty$.

We next prove attainment, including for fields in a compact interval.
Packing bounds the count per cell.  A uniform lower score bound therefore
gives a uniform entropy-rate bound.  On a fixed finite cube, the densities
$r_j$ of a maximizing sequence against the product $\pi$ satisfy
$\int r_j\log r_j\le C_Q$.  Their mass on $r_j>M>1$ is at most
$(C_Q+1/e)/\log M$.  For each cube and integer $M\ge2$, take a common
subsequence along which $r_j\wedge M$ converges weakly in $L^2$.  The
$L^2$ spaces have countable dense sets from rational rectangles on sorted
finite point lists.  A diagonal argument on coefficients in an orthonormal
basis gives weak limits.  These limits increase almost everywhere, by
testing their differences on events.  The tail bound shows that their
increasing limit integrates to one and gives convergence against every
bounded measurable local test.

The limiting marginals are consistent, stationary, and admissible.  To
construct the law, enumerate the cells and use ratios of successive finite
marginal densities as conditional densities, taking density one on
exceptional pasts.  A sorted finite list can be coded in $[0,1)$ by a count
prefix and interlaced binary digits of its scaled coordinates, using
terminating zeros at dyadic points.  The image and inverse are Borel.  Invert
each conditional distribution function with a fresh uniform variable,
using the empty list on the null exceptional set.  The finite-dimensional
laws then agree by induction.  The needed independent uniforms can be made
by splitting the binary digits of one uniform variable into disjoint
infinite subsequences.

Finite-box divergence is lower semicontinuous for these limits because
\[
 D(\mu\Vert\lambda)=\sup_{F\ \mathrm{bounded\ measurable}}
 \left\{E_\mu F-\log E_\lambda e^F\right\}.
\]
The upper bound follows from nonnegativity of divergence against the tilted
law, and truncated log densities give equality.  Taking the supremum of
finite-cube ratios proves lower semicontinuity of the entropy rate.  The
positive energy is lower semicontinuous by bounded local truncations.  The
negative energy and count are bounded local observables on admissible laws.
Thus a maximizing subsequence converges to a maximizer.  The same argument
works when the fields converge within a compact interval.

Every maximizing density is a supporting slope of the pressure.  Let
$h_j\downarrow h$ with $h_j>h$.  Densities of maximizers at $h_j$ dominate
the secant slopes from $h$.  A subsequential limit is a maximizer at $h$ by
the compactness just proved and the uniform count bound.  Hence the right
derivative is a maximizing density.  Reversing the inequalities gives the
left derivative.

Fix either extreme maximizing density.  The optimizers with that density
form a face.  In fact the score is affine on finite mixtures: in a finite
cube, the difference between mean component divergence and mixture
divergence is information about the component index, bounded by its finite
entropy.  Finite score of a mixture with positive weights also gives finite
component scores, using this bound and energy integrability.  Successively
maximize probabilities of events from a countable determining algebra of
local events on this face.  Each step leaves a nonempty sequentially compact
face.  Limits of choices from the nested faces give a law in every face,
and the determining algebra makes that law unique.  A split by a nontrivial
grid invariant event, including an event invariant modulo null sets, gives
two distinct stationary conditional laws in every face.  This is impossible.
Thus the chosen extreme density has a grid ergodic maximizer.

It remains to prove the Gibbs equivalence.  The kernel in a bounded region
uses $\nu$, the field, and all pairs touching the region, including pairs
with the fixed exterior.  The empty configuration has weight one.  Packing,
bounded attraction, and the summable tail make the kernel well defined for
admissible exteriors.  Factoring $\nu$ and separating the pairs touching a
smaller region prove kernel consistency.

First suppose that $P$ is a grid stationary Gibbs law.  For a grid cube
$Q$, the density of its conditional kernel relative to $G_Q$ is bounded
above, uniformly in the admissible exterior, by
\begin{equation}\label{eq:thermo-one-sided}
 \exp\{C_b|\partial Q|+C|Q|\epsilon_b\}.
\end{equation}
Exterior attraction improves the numerator by at most a surface exponential.
For the denominator, keep an empty strip of width greater than $b$ just
inside the boundary.  Adding the exterior to the remaining free box costs at
most $C|Q|\epsilon_b$ in energy.  Removing the strip from the free box
costs at most a surface exponential: drop positive terms touching it, bound
its counts and attractive terms by packing, and integrate its base measure.
This proves \eqref{eq:thermo-one-sided}.  There is no corresponding lower
bound: an exterior center can forbid a positive volume of insertions.

The upper bound survives mixing over exteriors.  In every fixed cube it
gives finite expected positive energy by comparison with the free weight.
The finite-box log-density identity then gives finite divergence against
$\pi^Q$.  Stationarity and the tail estimate give finite $E_P|U_0|$.
Moreover \eqref{eq:thermo-one-sided} bounds $D(P_Q\Vert G_Q)/|Q|$ by
$C_b|\partial Q|/|Q|+C\epsilon_b$.  Send the cube size to infinity and
then $b$ to infinity.  The relative-entropy identity now proves equality
in \eqref{eq:thermo-grid-score}.

Conversely, let $P$ be an optimizer.  The same identity gives
$D(P_Q\Vert G_Q)=o(|Q|)$.  Fix an inner grid cube $I$ and a bounded test
$F$ depending on $I$ and a fixed finite exterior neighborhood.  For $b$
above the short range, choose a grid collar around $I$ that contains the
neighborhood and every point within distance $b$ of $I$.  Let $K_b$ be the
interior kernel with the tail beyond $b$ removed.  Pack $m_Q$ disjoint
translates of the enlarged cube in $Q$, with $m_Q/|Q|$ bounded below for
each fixed $b$.  Define
\[
 L_t=tF-\log K_b(e^{tF}),\qquad t\in\mathbb R,
\]
where $K_b$ integrates only the inner variables.

Given the complement of the inner cubes, the conditional law under $G_Q$
has density at most $\exp(C_I m_Q\epsilon_b)$ relative to the product of
the collar kernels.  The collars give identical hard constraints and no
retained interaction between distinct inner cubes.  All discarded pairs
touch an inner cube and have distance greater than $b$.  Their total energy
lies between zero and $C_I m_Q\epsilon_b$, including pairs between inner
cubes.  Normalization gives the stated ratio.  This compares two interior
laws with the same hard constraints, not a kernel with the free law.

For each fixed exterior, the product expectation of the exponential of the
sum of the translated $L_t$ is one.  The entropy inequality therefore gives
\[
 m_Q E_PL_t\le D(P_Q\Vert G_Q)+C_I m_Q\epsilon_b.
\]
Divide by $m_Q$ and send $Q$ to infinity at fixed $b$.  The same ratio
estimate for one inner cube bounds the change in the log kernel integral by
$C_I\epsilon_b$ when the tail is restored.  Let $b\to\infty$.  For the full
kernel $K$,
\[
 E_P\bigl[tF-\log K(e^{tF})\bigr]\le0\qquad(t\in\mathbb R).
\]
Equality holds at zero.  Differentiation there gives $E_PF=E_PKF$; the
derivative of the log integral is bounded by $\|F\|_\infty$.  Products of
inner event indicators and finite exterior event indicators extend this
identity to all exterior events by uniqueness on the cylinder algebra.
Thus $K$ is the conditional law.  For an arbitrary bounded Borel region
inside $I$, factor the kernel on $I$ once more to obtain its conditional
identity.  This completes the Gibbs equivalence and the proof.
\end{proof}

For later changes of reference measure, we record the normalization in
\eqref{eq:thermo-grid-score}.  Suppose $R=Nl$ and partition one $R$-cell
$Q_0$ into $l$-cells $C$.  Let $H_C^V$ be the internal reference energy,
and let $m_l$ be the number of count sectors with $Z_l(n)>0$.  Write $\rho$
for the product over $C\subset Q_0$ of the uniform mixtures of these
canonical laws, and let $\pi_0=e^{-R^d}\nu$ on the whole $R$-cell.  For a
stationary law with finite scores and the required integrability,
\begin{equation}\label{eq:thermo-normalization}
 \mathcal D_{\pi_0}(P)=\mathcal D_\rho(P)+R^d-
 E_P\sum_{C\subset Q_0}
 \bigl(H_C^V+\log Z_l(n_C)+\log m_l\bigr).
\end{equation}
Indeed, the logarithm of $d\rho/d\pi_0$ is $R^d$ minus the displayed sum.
Integrate the log ratio in each finite box and divide by the site count.
Zero-weight sectors have zero probability under an admissible law with
finite Poisson divergence.  The reverse change requires integrability of
the positive internal energy.  No infinite positive energy is subtracted
from an infinite divergence.  The $R^d$ in
\eqref{eq:thermo-normalization} cancels the $R^d$ in the grid score.  In
particular, division of the count term by $AR^d$ gives
$\log m_l/(Al^d)$.

\subsection{Continuum translations and density}

\begin{corollary}\label{cor:thermo-continuum}
The two one-sided derivatives of $p_R(\alpha,h)$ are intensities of
translation-invariant, translation-ergodic Gibbs laws.  For any
translation-invariant, translation-ergodic Gibbs law, cubic averages
of $n_i/l^d$ converge in mean square to its intensity. The same conclusion
holds for a grid ergodic law, with its corresponding mean density.
\end{corollary}

\begin{proof}
Average a grid ergodic optimizer over uniform shifts in $[0,l)^d$.  Kernel
identities survive by translation covariance and integration.  Uniform
measure on the offset torus gives translation invariance.  Integrating the
translated counting measure over offsets and summing over cells gives
intensity $E_Pn_0/l^d$.

For an event invariant modulo null sets under every translation, countability
of the grid gives grid invariance in almost every shifted law.  Its
probability in each such law is zero or one.  This probability as a
function of the offset agrees almost everywhere with each of its translates.
Integrating over the translation and the offset shows that its values at
two independent uniform offsets agree almost surely.  The averaged law is
therefore translation ergodic.

For any admissible grid stationary law, the cubic averages of $n_i/l^d$ converge
in $L^2$ to a grid invariant variable.  To see this, take the closed span
of differences $F-F\circ\theta_i$ for coordinate shifts.  Its orthogonal
complement consists of invariant functions.  Averages of each difference
vanish in norm by cancellation on opposite faces, and the averages are
contractions.  The result follows by orthogonal decomposition.  A minimizing
sequence for the distance to the closed span is Cauchy by the parallelogram
identity, and variation along the span proves orthogonality of its residual.
Grid ergodicity makes the limit constant.

For a translation-invariant law, the same limiting variable is invariant
under every fixed real shift.  Packing bounds the difference between counts
in a cube and in its shift by a surface-order quantity.  Translation
ergodicity therefore also makes the limit constant.  No grid ergodicity is
inferred from continuum ergodicity.
\end{proof}

\subsection{A nonempty two-contact example}

Take $d=2$, let $v$ consist only of a unit hard core, and take
$J$ equal to the normalized indicator of the unit disk.  Let
\[
 w(t)=(1+t)^{-3}\log(e+t)^{-q},\qquad q\in\{1,2\}.
\]
The required radial integral is finite for both choices.  The first-moment
integrand is comparable at infinity to $1/(t\log^q t)$, so that moment
diverges for $q=1$ and converges for $q=2$.

The square packing gives $r>0$, and Lemma~\ref{lem:thermo-canonical}
gives finite $f$ below $r$.  For all sufficiently large $\alpha$, the
function $g(s)=f(s)-\alpha s^2/2$ at $r/4$ lies strictly above the chord
between its values at $0$ and $r/2$.  Minimize
\[
 h\longmapsto\max_{0\le s\le r}\{hs-g(s)\}-hr/4.
\]
The two outer points force this function to tend to infinity at both ends,
so a minimum exists.  At a minimum, the extreme maximizing densities bracket
$r/4$.  Indeed, along increments tending to zero from above, every limit
of displaced maximizers is a current maximizer by upper semicontinuity.  The
right difference quotient of the maximum before subtracting $hr/4$ lies
between the largest current maximizer and a displaced maximizer. The left
argument uses the smallest current maximizer.
The middle point cannot maximize because it lies strictly above the chord.
Thus there are at least two contacts.

Only countably many strengths admit three or more contacts at any field.
For the joint pressure
\[
 \max_s\{hs+\alpha s^2/2-f(s)\},
\]
each maximizing $s$ gives the supporting slope vector $(s,s^2/2)$.  Three
distinct vectors span a triangle with nonempty interior, and every point of
that triangle is a supporting slope.  Triangles at distinct parameter
points have disjoint interiors. Indeed, write $P(x)$ for this maximum at
$x=(h,\alpha)$. A common slope $u$ at $x\ne y$ forces equality in both
support inequalities, so $u\cdot(y-x)=P(y)-P(x)$. Only the intersection
of the triangles must lie on this line. Their interiors therefore contain
distinct rational points. Outside
the resulting countable set, every sufficiently large strength gives
exactly two contacts at the minimizing field.  Thus $M(\alpha,h)$ has
exactly two points for these choices.  This construction applies to both
tails and does not use the persistence result.

%% file: rounding.tex
\section{Divergent first moment}\label{sec:round}

We prove the divergent-moment part of Theorem~\ref{th:criterion}.  Fix
$R,\alpha>0$ and $h\in\mathbb R$, and suppose that
\[
 \int_0^\infty t^d w(t)\,dt=\infty.
\]
The reference potential is $V=v+w$.  Write
$v_0(x)=v(x)-\alpha R^{-d}J(x/R)$ for the entire finite-range part of
the interaction, including the attraction.  Constants below can depend on
$R,\alpha,h$ and the fixed interaction.  We use unit grid cells and the
variational formula of Proposition~\ref{prop:thermo-grid}.

The argument replaces a maximizing law by independent blocks, then clears
their boundary strips.  The bounded positive tail gives a covariance
estimate.  Its normalized weights detect fluctuations of the invariant
density, while their total mass is too large for such fluctuations to
persist.  This independent-block mechanism has a lattice counterpart in
\cite{GSI}; see also \cite{BCK} for background on the interface-moment
threshold.

Let $P$ be a maximizing grid law, and let $X_i$ be the number of centers in
cell $i\in\mathbb Z^d$.  Packing gives a uniform bound on $X_i$.  Put
\[
 Y=X_0-E_P X_0,\qquad
 C_z=E_P\bigl[Y(X_z-E_P X_0)\bigr].
\]
We first estimate the cost of making blocks independent.  The covariances
$C_z$ need not be nonnegative, so we retain their signs throughout.

\subsection{The block comparison}

Choose an integer $b$ larger than the core diameter and the range of $v_0$.
For an integer $L>2b$, tile the grid by cubes of $L^d$ cells with a uniform
random offset in $\{0,\ldots,L-1\}^d$.  At a fixed offset, take independent
samples of the corresponding cube marginal of $P$.  Empty the inner strip
of width $b$ in every cube, then average over offsets.  Call the resulting
stationary law $P_L$.  It is admissible: retained centers in different
blocks are farther apart than the core diameter.  The samples before
clearing need not be mutually admissible.

The entropy-rate increase from $P$ to $P_L$ is at most $C/L$.  Indeed, the
relative entropy of the retained marginal against its product Poisson
reference is at most that of the full cube marginal.  Emptying the strip
adds its volume to this upper bound.  The full cube divergence is at most
$L^d\mathcal D_\pi(P)$ by the supremum formula in
Section~\ref{sec:thermo}.  At a fixed offset, independence and coverage of
finite windows by whole blocks give the rate bound.  Convexity of relative
entropy preserves it under the offset average.  The strip occupies $O(L^{-1})$
of the cells, so the field term also changes by at most $C/L$.

Every surviving $v_0$ pair lies in one block and keeps its original joint
law.  Assign half of each old pair energy to each endpoint cell.  Every
missing pair touches the cleared strip: a pair crossing blocks has an
endpoint in the strip because the range is less than $b$.  Discarding a
positive pair can only improve the score.  Packing bounds the sum of the
negative pair costs at each strip cell, so the loss in the short-range
score is at most $C/L$.  In particular, this argument does not require a
surface bound on positive singular pair costs.

For the tail $w$ we compare energies \emph{before} clearing.  This is safe
even for incompatible samples because $w$ is bounded.  Clearing can only
decrease the nonnegative tail energy.  For cells separated by $z$, the
probability of belonging to different blocks is
\begin{equation}\label{eq:round-disconnect}
 d_L(z)=1-\prod_{j=1}^d(1-|z_j|/L)_+.
\end{equation}
This follows by counting offsets in each coordinate.  Within a block the
joint law is unchanged.  Across blocks, independence changes the expected
count product from $E_P X_0X_z$ to $(E_P X_0)^2$, a saving of $C_z$.

Set $a_0=\sqrt d$ and
\[
 \Delta_{a_0}(z)=w((|z|-a_0)_+)-w(|z|+a_0).
\]
For points in cells separated by $z$, their pair cost differs from
$w(|z|)$ by at most $\Delta_{a_0}(z)$.  Bounded cell counts therefore
bound the error in the difference of the two tail expectations by
$C\sum_z d_L(z)\Delta_{a_0}(z)$.  The term $z=0$ vanishes because
$d_L(0)=0$.

For every fixed $a_0>0$ we have the summability estimate
\begin{equation}\label{eq:round-shell}
 \sum_{z\in\mathbb Z^d}(1+|z|)\Delta_{a_0}(z)<\infty.
 \tag{S}
\end{equation}
To see this, write $w(r)=\int_0^{w(0)}\mathbf 1_{\{w(r)>s\}}\,ds$.
For $s>0$, the superlevel set is an initial interval with finite radius
$t_s$, with either endpoint convention.  A difference of its two
indicators requires $\bigl||z|-t_s\bigr|\le a_0$.  The disjoint unit
cubes centered at these lattice points fit in a shell of fixed thickness
around radius $t_s$.  Subtracting ball volumes bounds their number by
$C(1+t_s)^{d-1}$.  Their weighted count is at most $C(1+t_s)^d$.  Finally,
\[
 \int_0^{w(0)}t_s^d\,ds
 =d\int_0^\infty t^{d-1}w(t)\,dt<\infty.
\]
This also covers jumps of $w$ and uses no continuity assumption.

Since $d_L(z)\le |z|_1/L$, the comparison error is $O(L^{-1})$ by
\eqref{eq:round-shell}.  The same estimate and comparison with unit cubes
give $\sum_z w(|z|)<\infty$, so the relevant tail sums converge absolutely.
The score of $P_L$ cannot exceed that of $P$.  Hence, with
$W_L(z)=d_L(z)w(|z|)$,
\begin{equation}\label{eq:round-gain}
 \frac12\sum_{z\in\mathbb Z^d}W_L(z)C_z\le\frac{C}{L}.
 \tag{G}
\end{equation}
The factor $1/2$ counts unordered pairs.  This is an upper bound on the
signed saving, not a bound on its absolute value.

\subsection{The invariant density}

Let $S_L=\sum_z W_L(z)$.  We claim that $LS_L\to\infty$.  On the unit cube
centered at $z$,
\[
 \bigl||x|w(|x|)-|z|w(|z|)\bigr|
 \le \sqrt d\,w(|z|)+(|z|+\sqrt d)\Delta_{\sqrt d}(z).
\]
The sum of these errors is finite by \eqref{eq:round-shell}.  The divergent
integral therefore implies $\sum_z |z|w(|z|)=\infty$.  For each fixed $z$,
$Ld_L(z)\to |z|_1$.  Taking first a finite sum and then enlarging it gives
$LS_L\to\infty$.

For a unit coordinate step $e$, the weights also satisfy
\begin{equation}\label{eq:round-shift}
 \sum_z|W_L(z+e)-W_L(z)|
 \le \frac1L\sum_z w(|z+e|)
     +\frac1L\sum_z |z|_1\Delta_1(z)
 \le \frac{C}{L}.
\end{equation}
The first term uses $|d_L(z+e)-d_L(z)|\le1/L$.  The second uses
$d_L(z)\le |z|_1/L$ and the monotonicity of $w$.  Its finiteness follows
from \eqref{eq:round-shell} with $a_0=1$.

Let $U_z$ be the unitary grid shift on $L^2(P)$, and define
\[
 A_L=\frac1{S_L}\sum_z W_L(z)U_z.
\]
For all sufficiently large $L$ this is a contraction, and it fixes every
grid-invariant function.  By \eqref{eq:round-shift}, for every $F\in L^2(P)$,
\[
 \|A_L(F-U_eF)\|_2\le\frac{C\|F\|_2}{LS_L}\longrightarrow0.
\]
The closed span of coordinate differences is the orthogonal complement of
the invariant functions, as in Section~\ref{sec:thermo}.  Thus $A_L$
converges strongly to the invariant projection $\Pi$.  Dividing
\eqref{eq:round-gain} by $S_L$ and passing to the limit gives
\[
 0\le\frac12\|\Pi Y\|_2^2
 =\lim_{L\to\infty}\frac12\langle Y,A_LY\rangle\le0.
\]
Consequently every maximizing law has constant limiting empirical density
in mean square: the cubic count averages converge to $E_PX_0$.

Two maximizing densities cannot differ.  If they did, their equal mixture
would also maximize, by affinity of the score on finite mixtures in
Section~\ref{sec:thermo}.  Conditional on the mixture component, its cubic
count average has the corresponding mean.  Its variance is therefore at
least one quarter of the squared density gap, contradicting the preceding
conclusion for the mixture.

Proposition~\ref{prop:thermo-grid} says that both one-sided derivatives of
$p_R(\alpha,h)$ are maximizing densities.  They agree at the arbitrary field
$h$, so the pressure is differentiable everywhere in $h$.  Its derivative
is continuous: secant slopes to two fixed nearby endpoints bound all
intermediate derivatives from below and above.  First let the intermediate
field approach $h$, then bring the endpoints to $h$.  Every
translation-invariant Gibbs law is a grid stationary Gibbs law and hence a
maximizer by Proposition~\ref{prop:thermo-grid}.  All such laws therefore
have the same intensity.  This conclusion does not assert uniqueness of
the Gibbs law.

\begin{remark}
The stationary random translate of the two checkerboard count patterns has
$C_e=-1/4$ for each unit step $e$.  It illustrates why the covariance
estimate cannot be applied term by term.  No Gibbs property is asserted
for this example.

For $w(t)=(1+t)^{-d-1}\log^{-1}(e+t)$, the truncated first moment grows
only as $\log\log L$, but $LS_L$ still diverges.  The argument needs no
rate for convergence of $A_L$.  If the logarithm has exponent two instead,
the first moment is finite and $LS_L\le\sum_z |z|_1w(|z|)<\infty$.
Then division of \eqref{eq:round-gain} does not give the vanishing bound
used above.  The nonempty two-contact examples for both exponents appear in
Section~\ref{sec:thermo}.
\end{remark}

%% file: separation.tex
\section{Separation without a curvature bound}\label{sec:sep}

The separation argument uses a replacement comparison.  A random mask keeps
regions assigned to each contact and erases the rest.  Independent copies
then supply the retained spins.  The first-covering construction and its
entropy comparison follow \cite{Goel}.  The estimates below keep the weight
of each label, including labels whose weight tends to zero.

\begin{lemma}[Separation]\label{lem:sep}
Fix $d\ge2$, an integer $m\ge1$, and distinct real numbers
$a_1,\ldots,a_k$, where $2\le k<\infty$.  Distances on $\mathbb Z^d$ use
the maximum norm.  Nearest neighbors differ by one signed coordinate vector.
At each stage let the spins take values in a standard Borel space with
reference probability $\pi$.  Impose translation-invariant site and pair
constraints of range at most $m$.  Let
\[
 e_i=g(X_i)+\frac12\sum_{0<|z|\le m}D_z(X_i,X_{i+z}),
\]
where $g$ and the $D_z$ are nonnegative, measurable and bounded at each
stage, and $D_z(x,y)=D_{-z}(y,x)$.  Write $\mathcal D_\pi(P)$ for the
relative entropy per site against the product reference.  Suppose that $P$
maximizes
\[
 F(P)=-\frac{\mathcal D_\pi(P)}T-E_P(e_0+U_0)
       +E_Pb_0+\sum_z E_P B_z(X_0,X_z)
\]
over admissible stationary laws.  Here $U_i\ge0$ is a sum of within-site
and pair penalties of range at most $m$, with pair terms shared equally between
their endpoint sites.  The penalty can be unbounded.  Each of its terms
vanishes if either of its endpoints is replaced by a fresh spin as below.
The local residual $b_i$ depends on spins within distance $m$ of $i$ and
$|b_i|\le\eta$.  The tail terms satisfy
\[
 \epsilon:=\sum_{z\in\mathbb Z^d}(1+|z|)\|B_z\|_\infty\longrightarrow0,
\]
where the norms are taken over admissible configurations and $z=0$ is
allowed.  Assume also that $T\to\infty$ and $\eta\to0$.

For each label $c$ let $L_c$ and $u$ be measurable functions of one spin.
Suppose that fixed constants $B,C<\infty$ satisfy
\[
 (u(x)-a_c)^2\le L_c(x)\le B,
 \qquad D_z(x,y)\le C\bigl(L_c(x)+L_c(y)\bigr)
\]
for every label and admissible argument.  Assume the following conditions.
\begin{enumerate}
\item For every $s>0$, there is $\kappa_s>0$ such that, eventually,
$\min_c L_c(X_i)\ge s$ implies $e_i\ge\kappa_s$.  For fixed
$s_0,\gamma>0$, eventually every nearest pair $i,j$ with
$L_c(X_i)<s_0$ and $L_{c'}(X_j)<s_0$ for distinct labels satisfies
$e_i+e_j\ge\gamma$.
\item For each label $c$ there is a fresh law $\sigma_c$ that is admissible
with itself and with every admissible neighbor, and
\[
 \frac{D(\sigma_c\Vert\pi)}T+E_{\sigma_c}(g+L_c)\le\eta.
\]
\end{enumerate}
If the cubic spatial averages of $u$ converge in probability to a
deterministic constant, then
\[
 \operatorname{dist}(E_Pu,\{a_1,\ldots,a_k\})^2
 +\operatorname{Var}_P(u)\longrightarrow0.
\]
\end{lemma}

\begin{proof}
All logarithms are natural.  Constants denoted by $C$ and $c$ are positive
and depend only on the fixed dimension, range, labels and model bounds,
unless a subscript specifies another dependence.  Their values can change
between displays.  Put $\bar\eta=\eta+\epsilon$.

The product of a fresh law is an admissible stationary competitor.  The
bond bound and the fresh-law condition give it score at least $-C\bar\eta$.
All costs are nonnegative and the residual has absolute mean at most
$\bar\eta$.  Thus
\begin{equation}\label{eq:sep-energy}
 |F(P)|\le C\bar\eta,\qquad
 \frac{\mathcal D_\pi(P)}T+E_P(e_0+U_0)\le C\bar\eta.
\end{equation}
In particular, all finite-box input divergences are finite.  Indeed,
relative entropy is superadditive on disjoint sets against a product
reference.  The difference for two sets is their mutual information.  Tiling
a large cube with fixed cubes and discarding the remainder shows that the
cubic entropy rate is the supremum of the normalized finite-cube
divergences.  For a finite-alphabet stationary mask, subadditivity and a
boundary remainder give its entropy rate.

\medskip\noindent
\emph{The weighted replacement estimate.}
Let a finite-valued mask $M$, jointly stationary with the spins, partition the sites into
$A_1,\ldots,A_k$ and an erased set $E$.  It can depend on the entire input.
Put $p_c=P(0\in A_c)$ and omit zero weights.  Assume
\[
 E[L_c(X_0)\mid 0\in A_c]\le l\quad(p_c>0).
\]
Let $\partial A_c$ be the sites of $A_c$ within distance $2m$ of its
complement, and set
\[
 r=\sum_c P(0\in\partial A_c),\qquad
 s=\sum_c E[1_{\{0\in\partial A_c\}}L_c(X_0)].
\]
We prove
\begin{equation}\label{eq:sep-A}
 E[1_{\{0\in E\}}(e_0+U_0)]
 \le C\{s+(l+\bar\eta)r+\bar\eta P(0\in E)\}+\frac{h(M)}T.
\tag{A}
\end{equation}
No term on the right divides by a label weight.  This matters even for one
site: selecting a Bernoulli success of probability $p$ costs $\log(1/p)$
after conditioning, but its weighted cost is only $p\log(1/p)$.

Fix $c$ with $p_c>0$.  Take independent copies $(X^t,M^t)$ of the joint
input, and let $N_i$ be the first index for which $i\in A_c$ in that copy.
All $N_i$ are finite simultaneously almost surely.  Put fresh independent
$\sigma_c$ spins on the set $H_c$ of sites having a different winning index
within distance $m$.  At every other site use the spin from its winning
copy.  The resulting law $P^c$ is stationary and admissible: two interacting
old spins have the same winning index, and fresh spins are compatible with
all admissible neighbors.  The input masks need not have independent sites.

For any nonnegative function $f$ of one copy, the geometric series gives
\begin{equation}\label{eq:sep-selection}
 p_c E f(X^{N_i},M^{N_i})
 =E[1_{\{i\in A_c\}}f(X,M)].
\end{equation}
Set $Z_i=L_c(X_i^{N_i})$.  If $0<|i-j|\le2m$, then
\begin{align}
 p_c E[1_{\{N_i<N_j\}}(1+Z_i)]
 &\le E[1_{\{i\in\partial A_c\}}(1+L_c(X_i))],
 \label{eq:sep-early}\\
 E[1_{\{N_i<N_j\}}Z_j]&\le l\,P(N_i<N_j).
 \label{eq:sep-late}
\end{align}
For the first estimate, the earlier winning copy covers $i$ but not $j$.
For the second, split according to $N_i=t<N_j$.  That event depends only
on the first $t$ masks.  The later copies are independent of them, and the
conditional mean error of the first later copy covering $j$ is at most $l$.
We do not condition on the final replacement pattern.  The two orientations
of these estimates give
\begin{equation}\label{eq:sep-H}
 \sum_c p_c P(0\in H_c)\le Cr.
\end{equation}

We next compare entropies without charging the entropy of the stopped list
of copies.  For a finite cube $Q$, reveal the masks on
$Q^+=Q+[-m,m]^d$ until every site of $Q^+$ has been covered.  The stopped
list is countable valued.  Each list specifies separate mask events for the
copies, so their conditional spin laws remain independent.  It also fixes
which spins are retained.  Forgetting the list cannot increase the mean
divergence, by convexity.

Order $Q$.  For a mask value $w=M_{Q^+}$, let $d_i(w)$ be the expected
divergence from $\pi$ of the spin at $i$ conditional on $w$ and all earlier
spins in $Q$.  For any fixed subset of $Q$, its conditional divergence is
at most the sum of $d_i(w)$ over that subset.  Indeed, the chain rule
expresses it through shorter conditional pasts.  Each such conditional law
is a mixture of full-past conditional laws, and divergence is convex.  The
required densities exist because each positive mask atom has a conditional
box law dominated by $P_Q$ divided by its atom probability.

Drop the retained-subset restriction in these nonnegative sums.  Apply
\eqref{eq:sep-selection} and sum over labels.  A site belongs to at most one
$A_c$ in a copy.  Hence the weighted old-spin charge is at most
\[
 \sum_{i\in Q}E d_i
 =D(P_Q\Vert\pi^Q)+I(X_Q;M_{Q^+})
 \le D(P_Q\Vert\pi^Q)+H(M_{Q^+}).
\]
Add the fresh-spin divergences, divide by $|Q|$, and take the cube limit.
The fixed enlargement changes no entropy rate.  We obtain
\begin{equation}\label{eq:sep-17}
 \sum_c p_c\mathcal D_\pi(P^c)
 \le\mathcal D_\pi(P)+h(M)
   +\sum_c p_cP(0\in H_c)D(\sigma_c\Vert\pi).
 \tag{17}
\end{equation}
Neither the mean stopping time nor the entropy of the stopped list appears.

For the energy, the selection identity bounds retained site terms and
old-old bonds by their original contributions at unerased centers.  Extra
conditions can be dropped because the terms are nonnegative.  Fresh site
costs and fresh endpoint errors contribute at most $C\eta r$ after weighting.
For an old endpoint next to a fresh endpoint, compare their winning indices.
They agree since the old endpoint was not replaced. A site
within distance $m$ of the fresh endpoint has a different index.  Drop every
other condition and apply the same estimates to that witness, now at
distance at most $2m$.  This bounds the old endpoint error by the boundary
error plus $l$ times the boundary probability.  Summing the finitely many
choices yields
\begin{equation}\label{eq:sep-18}
 \sum_c p_c E_{P^c}e_0
 \le E[1_{\{0\notin E\}}e_0]+C\{s+(l+\eta)r\}.
 \tag{18}
\end{equation}
In particular, this estimate does not condition an old spin on surviving
replacement.

For $U$, truncate each nonnegative within-site or pair term.  A retained
term has its endpoints in one winning copy.  Apply the selection identity
to each endpoint share and drop the retention condition.  Every term touching
a fresh spin vanishes.  Monotone convergence then gives
\[
 \sum_c p_c E_{P^c}U_0\le E[1_{\{0\notin E\}}U_0].
\]
No absolute bound on $U$ is used.  If no replacement occurs within
distance $m$ of the center, its local residual comes from the selected
center copy.  Thus its weighted discrepancy from
$E[1_{\{0\notin E\}}b_0]$ is at most $C\eta r$.

For the tail, join $0$ to $z$ by a nearest-neighbor path of length at most
$d|z|$.  If the endpoint winning indices differ, some step starts in $H_c$.
By stationarity and the union bound, the weighted probability of an index
change or a replacement at either endpoint is at most
$C(d|z|+2)r$.  Otherwise the pair agrees with the selected center copy.
The selection identity and absolute summability bound the total weighted
discrepancy by $C\epsilon r$.

Combine these estimates with \eqref{eq:sep-17} and the fresh-law condition.
The weighted score is at least
\[
 F(P)+E[1_{\{0\in E\}}(e_0+U_0-b_0-\textstyle\sum_z B_z)]
 -C\{s+(l+\bar\eta)r\}-h(M)/T.
\]
Optimality bounds it above by $(1-P(0\in E))F(P)$.  The bounds on $F(P)$
and the residual prove \eqref{eq:sep-A}.  It also holds when all weights
vanish.

\medskip\noindent
\emph{The cost of an incorrect tile.}
Choose a uniform independent offset modulo $K$ and tile the lattice by cubes
of side $K$.  Expectations of covariant site quantities equal expected tile
averages: sum over offsets and translate the input.  Put $a=1-1/d$.
Decrease $s_0$ if necessary so that $2\sqrt{s_0}$ is less than the minimum
spacing between labels.  A site with error below $s_0$ has a unique mark.
Fix $0<\delta<s_0/2$.  A tile is good if some mean label error is at most
$\delta$.  That label marks more than half its sites and is unique.  Let
$I$ contain every bad tile and both ends of each nearest good pair with
different labels.

There is a constant $c_0>0$, independent of $\delta$ and $K$, such that
each bad tile, or the union of a conflicting pair, satisfies
\begin{equation}\label{eq:sep-10}
 \sum_{i\in Q}e_i\ge c_0\delta^a K^{d-1},
 \tag{10}
\end{equation}
once $K$ is sufficiently large for the fixed $\delta$.  To see this, put
$v=\delta K^d/(4(B+1))$.  If a bad tile has at least $v$ sites whose
minimum error is at least $\delta/4$, their cost is at least
$\kappa_{\delta/4}v$.  Choose $K$ so that this exceeds the displayed lower
bound.  Otherwise, every label faces at least $v$ sites marked differently.
If not, its mean error is at most $\delta/4+2Bv/K^d<\delta$.  The most
frequent mark occupies at least $(K^d-v)/k$ sites.  In a conflicting pair,
either good mark occupies at least $K^d/2$ sites and faces at least that
many sites with the other mark.  Thus a mark splits the box into two sets,
with smaller size $b\ge c\delta K^d$ and $b\le |Q|/2$.

Take a uniform point in the smaller set. Delete each coordinate in turn.
The resulting entropies sum to at least $(d-1)\log b$. Expand the
projection entropies in coordinate order.  Conditioning on all preceding
coordinates only decreases each term, and each coordinate occurs $d-1$
times.  Since entropy is at most the logarithm of support size, some
projection occupies at least a fraction $(b/|Q|)^a$ of its face, since
the face sizes multiply to $|Q|^{d-1}$. Full
lines occupy at most $b/|Q|$ of that face.  The difference is at least
$(1-2^{-1/d})(b/|Q|)^a$.  Each remaining nonempty line crosses either an
edge between different marks or an edge with an unmarked endpoint.  Such an
edge costs at least $\min(\gamma,\kappa_{s_0})$ in endpoint costs.  A site
is counted at most $2d$ times.  This proves \eqref{eq:sep-10}.

Connect tiles of $I$ by steps of length at most three and call the resulting
sets original components.  For each tile in a stationary union of original
components, choose a witness box from \eqref{eq:sep-10} by a fixed direction
order.  The witness lies in the union.  A tile belongs to at most $1+2d$
witnesses.  Translating each possible witness to the origin and summing
therefore gives the same lower bound in expectation with this fixed loss.

\medskip\noindent
\emph{Removing small components.}
For each integer $n\ge1$, construct a mask at scale $n$.  Start from
singletons of $I$.  In round $j=1,\ldots,n$, simultaneously connect groups
of mass at least $j$ at distance at most $Dj^2$, for an integer $D\ge100$.
Mass means number of tiles.  Include infinite components.  A group that is
too small in a round never changes again.  Let $I_n$ be the union of final
groups of mass at least $n$, and let $q=P(0\in I_n)$ in tile coordinates.
Round one makes $I_n$ a union of whole original components.  A final group of
mass $j<n$ has distance greater than $Dj^2$ from every other final group of
at least its mass: both were active in round $j$.

Temporarily assign label $1$ to bad tiles.  Assign every nonzero nearest-edge
difference of the integer labels to its incident original component.  This
assignment is unique.  On an elementary square, all nonzero differences
belong to the same component.  The differences assigned to each component
therefore integrate to an integer primitive: elementary-square commutations
and backtracking leave path integrals unchanged.  For a finite component,
normalize the primitive to zero outside its bounding rectangle enlarged by
one.  That exterior is connected when $d\ge2$: keep one coordinate outside
while moving another beyond its upper face, then move all coordinates to a
common exterior corner.  Every exterior edge has zero assigned difference.

Subtract the primitives of \emph{all} original components outside $I_n$,
then map integers to labels by a fixed map that fixes the original labels.
The sum is locally finite: each such component has fewer than $n$ tiles and
diameter at most $3n$.  Corrected labels are constant on nearest-connected
parts of $I_n^c$.  For a small group of mass $j$, the union of the enlarged
rectangles of its original components lies within distance $4j$ of the
group and has at most $C_dj^d$ tiles.  Call the tiles in these rectangles
exceptional.  They avoid $I_n$ and its distance-one neighbors.  Outside
$I_n$, every nonexceptional tile is good and keeps its original label.

Fix $j<n$ and a label $c$. For each mass-$j$ group, consider the union of
its enlarged rectangles. If it contains a tile of corrected label $c$,
choose the lexicographically first such tile in this union.
Center a cube of radius $\lfloor Dj^2/5\rfloor$ there.  The cubes are
disjoint for this mass and avoid $I_n$, since
$8j+2Dj^2/5<Dj^2$.  Each cube has constant corrected label $c$.  Spread
one unit from each exceptional tile of that group with label $c$ uniformly
over its cube. An overlap between unions can only increase the outgoing
count. Each recipient receives at most $C_dD^{-d}j^{-d}$ at this mass. Expected
outgoing and incoming charges agree by summing over displacements and using
stationarity.  Sum over exact masses.  Since $d\ge2$,
\[
 P(0\text{ exceptional, label }c)
 \le C_dD^{-d}P(0\notin I_n,\ \text{label }c).
\]
Both labels here are corrected labels.
Choose $D$ so that $C_dD^{-d}\le\delta$.  This estimate holds for each
label separately, however small its weight.

Let $U$ be the sites in tiles of $I_n$.  For an integer
$K/8\le t\le K/4$, erase all sites within distance $t$ of $U$.  Retain all
other sites by their corrected tile labels.  Take $K>40(m+1)$.  Each tile
outside $I_n$ retains a central fraction bounded below by a fixed positive
constant.  Its total label error is at most $\delta K^d$ unless it is
exceptional, and is always at most $BK^d$.  The preceding estimate gives
$l\le C\delta$ for every positive retained label weight.  The bounded
neighborhood of each erased tile and the witness estimate give
\begin{equation}\label{eq:sep-mask-cost}
 P(0\in E)\le Cq,\qquad
 E[1_{\{0\in E\}}e_0]\ge c\delta^a q/K.
\end{equation}

Every site in $\partial A_c$ lies at distance in $(t,t+2m]$ from $U$.
Otherwise a coordinate path inside its radius-$2m$ cube avoids erasure
and keeps the corrected label.  These boundary sites lie in good neighbor
tiles of $I_n$ with their original labels.  Such tiles have total fraction
at most $Cq$ and total mean error at most $C\delta q$.  Each site occurs for
at most $2m$ choices of $t$.  Averaging selects a deterministic width with
\begin{equation}\label{eq:sep-boundary}
 r+s/\delta\le Cq/K.
\end{equation}

\medskip\noindent
\emph{Mask entropy.}
The required entropy estimate is
\begin{equation}\label{eq:sep-14}
 h(M)\le C_DK^{-d}q\left(1+\frac1n\log\frac1q\right),
 \tag{14}
\end{equation}
with the right side interpreted as zero when $q=0$.  Fix $n$ before taking
the volume limit.  Run the grouping on $I$ restricted to a cube of $V$
tiles.  Keep old graph edges and insert edges between active tiles within
the round distance.  The graph components are exactly the groups.  Activity
in round $j$ means that the preceding graph contains a connected set of
$j$ vertices through the tile.  This test explores at most $j-1$ graph
steps.  Induction gives a finite input dependence radius for each round and
for final membership.  Thus a collar of $o(V)$ tiles suffices to correct
the restriction.  If $N$ is the recorded mass in groups of size at least
$n$, then $E N/V\to q$.

In each recorded group retain merging links in round order, discarding
cycles, to form a spanning tree.  Fix the tie choices.  There are at most
$N/n$ roots.  With $x=E N/(nV)$, coordinate subadditivity, concavity of
binary entropy and the bound $H_2(x)\le x\log(e/x)$ give root entropy at
most $Vx\log(e/x)$.

Given the roots, describe each tree in root order by depth-first traversal.
One bit distinguishes descent from return, and return at the root ends the
tree.  On descent give the signed displacement in binary, with each
magnitude length prefixed in unary.  The code is uniquely parsed and
prefix free for fixed roots.  A round-$j$ link costs at most
$C_D(1+\log j)$ bits.  Charge its cost at the merger to the smaller current
tree, whose size $b$ is at least $j$, equally over its vertices.  Each
charged vertex then belongs to a tree at least twice as large.  Grouping
the possible $b$ by powers of two bounds the total charge per vertex by
$C_D\sum_{h\ge0}(1+h)2^{-h}<\infty$.  Including return bits, the code
length is at most $C_DN$.  Its mean length times $\log2$ bounds conditional
entropy: prefix intervals are disjoint, and comparison with their normalized
weights gives the claim by nonnegativity of divergence.

Record exact membership in the collar with raw bits.  At most $\log k$ per
complementary component records the remaining labels.  Deleting vertices
gives at most $1+2d\#(I_n\cap Q)$ complementary components in a tile
cube $Q$.  A fixed enlargement determines erasure in the desired window,
and the offset has bounded entropy.  Divide by site volume, take the limit,
and use $(\log n)/n\le1$ to obtain \eqref{eq:sep-14}.

\medskip\noindent
\emph{Choice of scales and the limit.}
Insert \eqref{eq:sep-mask-cost}, \eqref{eq:sep-boundary} and
\eqref{eq:sep-14} into \eqref{eq:sep-A}.  For $q>0$, multiply by $K/q$:
\[
 c\delta^a\le C\delta+CK\bar\eta+
 \frac{C_D}{TK^{d-1}}
 \left(1+\frac1n\log\frac1q\right).
\]
First choose $\delta$ so small that $C\delta\le c\delta^a/4$.  This uses
$a<1$, not a curvature bound.  Fix $D$ as above, then choose $K$ for the
witness and collar estimates.  Advance the stage until the two marking
thresholds and the neighbor bound hold, and until each of the two remaining
constant terms costs at most $c\delta^a/4$.  For every $n$,
\begin{equation}\label{eq:sep-qn}
 q_n\le\exp\left(-\frac{c\delta^a T K^{d-1}n}{4C_D}\right),
\end{equation}
with the same conclusion when $q_n=0$.  The entropy-rate limit was taken
separately for each fixed $n$.  No finite-volume error is divided by a
vanishing $q_n$.

Every original component of size at least $n$ lies in $I_n$.  Therefore,
by countability, no original component is infinite almost surely.  The
probability that a tile is covered by an enlarged rectangle of a size-$j$
original component is at most $(8j+1)^dq_j$, by stationarity and the
distance bound.  For fixed scales the sum over $j$ tends to zero as the
stage advances, by \eqref{eq:sep-qn} and $T\to\infty$.  Almost surely only
finitely many such rectangles meet a given tile: finitely many components
of each fixed size can do so, and the sum of their probabilities is finite.

Subtract every original-component primitive and apply the same map back to
labels.  The gradient vanishes before the map, so the resulting label
$C_*$ is spatially constant and translation invariant on the marked space.
Outside all enlarged rectangles, each tile is good with this label.  Hence
\[
 E|u_0-a_{C_*}|^2
 \le\delta+B\sum_{j\ge1}(8j+1)^dq_j.
\]
The same bound holds for any cubic average of $u$ by convexity and
stationarity.  Since $u$ is uniformly bounded, the assumed convergence in
probability of those averages to a deterministic constant also holds in
mean square.  Stationarity identifies that constant with $E_Pu$.  Thus the
same bound controls the squared distance of $E_Pu$ to the label set.  The
triangle inequality in mean square bounds $\operatorname{Var}_P(u)$ by
four times the same right side.  Take the stage limit superior first, with
$\delta,D,K$ fixed, and then let $\delta\downarrow0$.
\end{proof}

%% file: particles.tex
\section{From particles to a density jump}\label{sec:particles}

We pass from the particle model to the separation lemma.  The reference
interaction is $V=v+w$ throughout.  Empty strips remove the short-range
interaction between fresh subcubes, but they do not remove the tail $w$.
We keep the tail as a summable residual.  We also keep positive singular
interactions across subcube faces as a separate nonnegative penalty.  The
finite-range persistence result in \cite{Goel} provides a precedent for this
part of the argument.

The thermodynamic results of Section~\ref{sec:thermo} supply the inputs used
below.  In particular, $f$ is lower semicontinuous and bounded below on
$[0,r]$.  If $n/L^d\to s$, then
\[
 \limsup_{L\to\infty}L^{-d}\log Z_L(n)\le -f(s).
\]
At every finite point of $f$, there are matching lower witnesses for all
large real $L$, even with a fixed boundary strip left empty.  The pressure
has the grid variational formula of Section~\ref{sec:thermo}.  Its two
one-sided field derivatives are densities of grid optimizers with
deterministic spatial averages, and each has a translation-ergodic Gibbs
realization.  Every translation-ergodic equilibrium law is also such an
optimizer.  The physical canonical free energy is the convex dual of the
pressure.  The base measure $\nu$ is unnormalized and factors over disjoint
sets.

\subsection{The particle score}

Assume first that $\int_0^\infty t^d w(t)\,dt<\infty$.  Take any sequence of
positive real $R\to\infty$.  We use either $\alpha\to\alpha_0>0$ and $A=1$,
or $\alpha\to\infty$ and $A=\alpha$.  In the latter case assume that $v$ is
finite almost everywhere outside the core.  Put
\[
 \lambda=h/A\to t,\quad \gamma=\alpha/A,\quad T=AR^d,\quad
 N=\lfloor\sqrt R\rfloor,\quad l=R/N.
\]
Eventually $A\ge1$ and $\gamma$ is bounded above and away from zero.  Divide
space by $R$ and write $Q_i=i+[0,1)^d$.  Each site contains $N^d$ subcubes
$C$ of physical side $l$.  If $C$ contains $n_C$ particles, set
$s_C=n_C/l^d$ and let $s(x)=s_C$ on the corresponding scaled subcube.  Then
$u_i=\int_{Q_i}s$ is the particle count in the physical site divided by
$R^d$.  Repeating a subcube with gaps of width $a$ gives
$s_C\le r(1+a/l)^d$.

Let $m_l$ be the number of counts with positive free weight $Z_l(n)$.
The empty count is included, and packing gives $\log m_l=O(\log l)$.
In each subcube choose uniformly among these counts, then choose the free
conditional canonical law.  Let $\pi$ be the product law in one site.
We impose all hard constraints separately.  On an allowed count sector,
the log density of this subcube law relative to $\nu$ is
\[
 -H_C^V-\log Z_l(n_C)-\log m_l,
\]
where $H_C^V$ counts each internal unordered pair once.

The entropy change needs care when $v$ has positive singularities.  At a
fixed stage the list of positive weights is finite.  Finite physical entropy
and finite mean energy imply absolute continuity relative to $\pi$ on each
finite grid box.  The law avoids infinite energies and null count sectors,
and the reference density is positive on the remaining set.  Integrating the
log density gives the entropy change, including its specific limit.

Conversely, let $Y$ be the sum of positive terms of $V$ internal to the
individual subcubes of one site.  It does not include cross-subcube pairs.
Packing and the finite range of $v^-$ bound the absolute sum of internal
negative terms at each fixed stage.  The reference density therefore gives
$E_\pi e^{Y/2}<\infty$.  If the specific divergence of $P$ against $\pi$
is finite, product superadditivity gives finite one-site divergence.  Compare
the one-site law with the tilt by $e^{(Y\wedge L)/2}$ and send $L$ to
infinity.  This yields
\[
 \frac12 E_P Y\le D(P_0\Vert\pi)+\log E_\pi e^{Y/2}.
\]
Thus the reverse entropy change is valid when the cross-subcube penalty
below is finite.  Infinite divergence or penalty gives score $-\infty$.
No infinite positive pair term is subtracted from an infinite divergence.

Define
\[
 W_l(n)=\frac{\log Z_l(n)}{Al^d}+\lambda\frac n{l^d}
       +\frac\gamma2\left(\frac n{l^d}\right)^2.
\]
The maximum and the deficit are
\[
 M_l=\max_{Z_l(n)>0}W_l(n),\qquad G_l(n)=M_l-W_l(n).
\]
For $K(x,y)=J(x-y)(s(x)-s(y))^2$, put
\begin{align*}
 g_i&=N^{-d}\sum_{C\subset Q_i}G_l(n_C)
       +\frac\gamma4\int_{Q_i\times Q_i}K(x,y)\,dx\,dy,\\
 D_{j-i}&=\frac\gamma2\int_{Q_i\times Q_j}K(x,y)\,dx\,dy
       \quad(j\ne i),\\
 e_i&=g_i+\frac12\sum_{j\ne i}D_{j-i}.
\end{align*}
The support of $J$ fixes an integer site radius $m$ for the nonzero $D_z$.
Take $m$ large enough also for the range of $v$ at late stages.

Let $U_i$ contain every finite $v^+$ pair across different subcubes,
divided by $T$ and shared equally between its endpoint sites.  Infinite
terms remain hard constraints.  Thus $U_i\ge0$.  We do not bound $U_i$ by
a face area.  For example, a pair at distance $a+\varepsilon$ across a face
can cost $1/\varepsilon$ when $v(x)=1/(|x|-a)$ for $a<|x|<a+1$.

The local residual $b_i$ contains the positive score from $v^-$ across
different subcubes.  Disjoint balls of radius $a/2$ bound the number of
centers near each face by $Cl^{d-1}$ and the number of partners per center
by a constant.  Hence this part is uniformly $O(1/(Al))$.

Add to $b_i$ the exact attractive score minus its spread version.  The exact
term, with endpoint sharing, is
\[
 \frac{\gamma}{2R^{2d}}\sum_{p\in RQ_i}\sum_{q\ne p}
 J((p-q)/R),
\]
and the spread term is
\[
 \frac\gamma2\int_{Q_i\times\mathbb R^d}J(x-y)s(x)s(y)\,dx\,dy.
\]
Inserting the omitted diagonal costs at most $CR^{-d}$.  Each subcube pair
has equal mass in the two formulas, at most $CN^{-2d}$ before the kernel.
For a fixed relative subcube displacement $z$ there are $N^d$ first
subcubes.  The error is therefore at most
\[
 CR^{-d}+CN^{-d}\sum_z
 \operatorname{osc}_{(z+[-1,1]^d)/N}J=o(1).
\]
For the convergence, choose a rectangular partition of an enclosing box
whose Darboux upper and lower sums differ by less than $\varepsilon$.
Expanded mesh boxes meeting partition faces have normalized count
$O_\varepsilon(1/N)$.  On the others, the oscillation is bounded by that of
the partition cell.  The ordinary mesh boxes inside those cells are disjoint
and have volume $N^{-d}$ each.  Letting $\varepsilon\downarrow0$ proves the
claim without continuity of $J$.

Measurable versions do not change these integrals or the particle laws.
For $J$ use the limit of suprema on shrinking open balls.  This version
agrees with $J$ at continuity points and retains the needed Darboux bounds.
For $v$ use an even Borel version with the same bounds, range and core.
At fixed $R$, null displacement sets remain null after scaling.  Integrating
one coordinate excludes them for internal pairs.  For a fixed locally finite
exterior, the corresponding exceptional set is a countable union of null
sets for each interior coordinate.

By evenness and site stationarity, the two square terms in
$2s(x)s(y)=s(x)^2+s(y)^2-(s(x)-s(y))^2$ have equal expectations in the spread
integral.  For the second square term, split $y$ into sites, translate by
the site index, exchange variables and sum over the opposite index.  Since
$\int J=1$, the spread score gives the quadratic term in $W_l$ minus the
gradient terms in $e_i$.  This uses no stationarity under subcube shifts.

Finally let $b_{i,z}$ be minus the cross-subcube $w$ energy divided by $T$,
for endpoints in sites $i$ and $i+z$, with factor $1/2$ for ordered pairs.
The case $z=0$ is included.  These are actual pair costs, not products of
mean densities.  If $j\le |p-q|<j+1$, the first center is within $j+1$ of a
subcube face.  Packing bounds the number of such centers in a site by
$CR^d\min(1,(j+1)/l)$.  A thickened shell bounds partners by
$C(j+1)^{d-1}$.  For each of the finitely many $|z|_\infty\le2$,
\[
 \|b_{i,z}\|_\infty\le
 \frac{C}{Al}\sum_{j\ge0}(j+1)^d w(j)=O(1/(Al)).
\]
For $j\ge2$ compare the sum with the integral over $[j-1,j]$ using
monotonicity.  For $k=|z|_\infty\ge3$ the distance is at least $Rk/2$, so
$\|b_{i,z}\|_\infty\le CR^d w(Rk/2)/A$.  There are at most $Ck^{d-1}$
offsets at distance $k$.  Comparison on $[R(k-1)/2,Rk/2]$ gives
\begin{equation}\label{eq:particle-tail}
 \sum_z(1+|z|_\infty)\|b_{i,z}\|_\infty
 \le \frac C{Al}+\frac C{AR}\int_R^\infty t^d w(t)\,dt=o(1).
\end{equation}
The norms are over admissible inputs.  The near estimate is per offset,
not an interchange of a supremum with an infinite sum.  For example,
$w(t)=(1+t)^{-d-1}\log^{-2}(e+t)$ has a finite first moment but a divergent
second moment.  Replacing the exponent $2$ by $1$ makes the first moment
diverge, and this estimate no longer applies.

Write $\mathcal D_\pi(P)$ for relative entropy per site against the product
of the site law $\pi$.  The entropy change and the preceding identities give
\begin{equation}\label{eq:particle-score}
 \frac{p_R(\alpha,h)}A=M_l+\frac{\log m_l}{Al^d}
 +\sup_P\left\{-\frac{\mathcal D_\pi(P)}T+
 E_P\left[-e_0-U_0+b_0+\sum_z b_{0,z}\right]\right\},
\end{equation}
where the supremum is over admissible grid-stationary laws.  In particular,
the count-mixture term has a plus sign.  To check the normalization, put
$\pi_0=e^{-R^d}\nu$ for the one-site Poisson probability.  For finite scores,
\[
 \mathcal D_{\pi_0}(P)=\mathcal D_\pi(P)+R^d
 -E_P\sum_{C\subset Q_0}
 \bigl(H_C^V+\log Z_l(n_C)+\log m_l\bigr).
\]
This follows by integrating $\log(d\pi/d\pi_0)$ in finite boxes and dividing
by the number of sites.  The term $R^d$ cancels the Poisson normalization in
the grid formula.  The count factor then contributes
$+\log m_l/(Al^d)$ because $R=Nl$.  The exponential moment above justifies
the reverse change.  Cross-face positive costs remain in $U$.

\subsection{Contacts and local tests}

In the bounded-strength case put
$\Phi_t(s)=ts+\alpha_0s^2/2-f(s)$.  In the cold case put
$\Phi_t(s)=ts+s^2/2$.  Let $M$ be the maximizing set on $[0,r]$.
We first show that $M_l\to\max\Phi_t$.  For the upper bound, take a
convergent subsequence of maximizing densities and use the canonical upper
bound.  In the cold case the linear bound on negative energy and
$\nu(\text{all})=e^{l^d}$ give $\log Z_l(n)\le Cl^d$ uniformly.
For the lower bound use the empty-strip witnesses at each contact.  Cold
contacts can only be $0$ and $r$ by strict convexity.  To reach $r$, choose
finite points $s_j\to r$.  For each fixed $j$, the strip witnesses eventually
have density within $1/j$ of $s_j$ and normalized log weight at least
$-1/j$ after division by $A$.  Increase $j$ only after each threshold holds.
No relation between $R$ and $\alpha$ is needed.

The same subsequence argument gives, for every $\varepsilon>0$, an eventual
constant $c(\varepsilon)>0$ such that
\begin{equation}\label{eq:particle-deficit}
 \operatorname{dist}(s_C,M)\ge\varepsilon
 \quad\Longrightarrow\quad G_l(n_C)\ge c(\varepsilon).
\end{equation}
Otherwise a limiting density of violating counts would maximize $\Phi_t$.

For each contact $a_c$, choose one common witness count in every subcube.
Take independent canonical laws conditioned on leaving an empty boundary
strip in each subcube. Its width exceeds both the range of $v$ and the
core diameter. Call the resulting site law $\sigma_c$, and
write $Z_l^{\rm in}$ for its restricted subcube weight.  It is compatible
with every admissible neighbor.  Every $U$ term touching a fresh site
vanishes, as does the short-range interaction between fresh subcubes.
The tail $w$ need not vanish there and remains in
\eqref{eq:particle-tail}.  All internal density differences vanish.  Each
subcube contributes $\log(m_lZ_l/Z_l^{\rm in})$ to the divergence, so
\begin{align*}
 \frac{D(\sigma_c\Vert\pi)}T+E_{\sigma_c}g_i
 &=M_l-\left(\frac{\log Z_l^{\rm in}}{Al^d}+\lambda s_C+
              \frac\gamma2s_C^2\right)
   +\frac{\log m_l}{Al^d}=o(1).
\end{align*}
The product of these laws for one contact gives a lower bound $-o(1)$ on the
supremum in \eqref{eq:particle-score}.  Nonnegativity and the residual
estimates give the upper bound $o(1)$.  Thus the normalized pressure tends
to $\max\Phi_t$, even when $M$ is infinite.

Now suppose that $M$ is finite and has at least two elements.  Put
$L_c=\int_{Q_i}(s-a_c)^2$.  The fresh error tends to zero.  Jensen gives
$(u_i-a_c)^2\le L_c$, and
\[
 |s(x)-s(y)|^2\le2|s(x)-a_c|^2+2|s(y)-a_c|^2
\]
gives the bond bound required by Lemma~\ref{lem:sep}.  The site costs are
bounded at each fixed stage.

We verify the local tests even when $J$ is annular.  Let $B$ be one unit
site or two face-sharing sites.  A positive lower Darboux sum gives a ball
of radius $\rho$ on which $J\ge j_0>0$; its center need not be zero.  Put
$v_*=|B(0,\rho/2)|$ and choose an integer
$n>2\sqrt{d+3}/\rho$.  Let $\gamma_*>0$ be a lower bound for $\gamma$ at
late stages.  Then
\begin{equation}\label{eq:annular-variance}
 \int_B(s-\bar s_B)^2\le C_*\sum_{Q_i\subset B}e_i,
 \qquad C_*=\frac{2^{d+3}n^2}{j_0v_*\gamma_*}.
\end{equation}
Indeed, set $F(x)=\int J(x-y)(s(x)-s(y))^2\,dy$.  When
$|x-x'|<\rho/2$, the two translated reflected balls of partners overlap in
volume at least $v_*$.  Averaging the two-step square inequality over this
overlap bounds $(s(x)-s(x'))^2$ by
$2(F(x)+F(x'))/(j_0v_*)$.

Take independent uniform points $X,Y$ in $B$ and divide their segment into
$n$ equal steps.  Each subdivision point lies in $B$ and has density at
most $2^d/|B|$: one coefficient in its convex combination is at least
$1/2$, so condition on the other point and change variables.  Each step has
length below $\rho/2$.  Cauchy--Schwarz bounds the squared endpoint
difference by $n$ times the sum of squared step differences.  Taking
expectations and multiplying by $|B|/2$ bounds the variance integral by
$2^{d+1}n^2\int_B F/(j_0v_*)$.  The gradient part of the site score sum is
$(\gamma/4)\int_B F$, which proves \eqref{eq:annular-variance}.  Partners
outside $B$ are essential.  For a normalized indicator of
$3\sqrt d<|x|<4\sqrt d$, the integral over $B\times B$ alone vanishes even
for a nonconstant profile.

The variance bound and \eqref{eq:particle-deficit} give the first uniform
test in Lemma~\ref{lem:sep}.  For an explicit choice, suppose
$\min_c L_c\ge\tau$.  If the one-site variance is at least $\tau/8$, the
site cost is at least $\tau/(8C_*)$.  Otherwise the site mean is at distance
at least $\sqrt{7\tau/8}$ from each contact.  At least half the site lies
within $\sqrt\tau/2$ of that mean.  On that set the profile is at least
$\sqrt\tau/4$ from every contact.  If $b_\tau>0$ is the eventual deficit
bound at that distance, one can take
$\kappa_\tau=\min\{\tau/(8C_*),b_\tau/2\}$.  If no such counts exist, the
second case is impossible.

For the second test let $\Delta$ be the minimum contact spacing and take
$s_0=\Delta^2/16$.  Nearest sites with errors below $s_0$ for distinct
labels have mean difference at least $\Delta/2$.  Their two-site variance
is at least half its square.  Their combined cost is therefore at least
$\Delta^2/(8C_*)$ by \eqref{eq:annular-variance}.

The penalty $U$ does not satisfy the lemma's bond bound.  Apply the product
comparison in the proof of Lemma~\ref{lem:sep} with $-U$ in the score.
An unreplaced bond has both endpoints from one selected copy.  For each
endpoint share, the selection identity and nonnegativity bound the weighted
retained cost by the original share on the unerased set.  The same argument
holds for within-site penalties.  Truncate each term first and pass to the
limit by monotone convergence.  Every other $U$ term vanishes because a
fresh site has empty strips.  Thus the erased nonnegative penalty is added
to the left side of the lemma's replacement inequality.  Its proof is
otherwise unchanged.  The weighted residual
\eqref{eq:particle-tail} meets the lemma's tail extension.

Consequently, for every such sequence and every optimizer with deterministic
spatial density,
\begin{equation}\label{eq:particle-exclusion}
 \operatorname{dist}(E_Pu_0,M)^2+\operatorname{Var}_P(u_0)\longrightarrow0.
\end{equation}
The cubic averages of $u_i$ are the physical cube densities.  In
particular, every translation-ergodic equilibrium density approaches $M$.
No contact curvature or rate of contact growth enters this conclusion.

\subsection{Pressure and jump endpoints}

The limiting pressure formula also holds when the first moment diverges.
For $B>0$ put $w_B(t)=w(t)1_{t\le B}$ and let $f_B$ and $p_R^B$ be the
corresponding quantities.  The shell estimate of Section~\ref{sec:thermo}
gives $\epsilon_B\to0$ such that truncation adds between zero and
$n\epsilon_B$ to each allowed log weight.  A zero weight remains zero.
The same bound holds with the Kac term present, uniformly in its strength
and range.  Density windows therefore give, in the extended sense,
\[
 f_B(s)\le f(s)\le f_B(s)+s\epsilon_B,
 \qquad 0\le p_R^B(\alpha,h)-p_R(\alpha,h)\le r\epsilon_B.
\]
For the first inequality, bound densities in a window by $s+\delta$ and
then shrink the window.  The finite domains agree.  The proposed limiting
pressures differ by at most $r\epsilon_B$ as well.  Apply the pressure limit
above at fixed $B$ and let $B\to\infty$.  Thus, for every summable tail,
\begin{equation}\label{eq:maxwell-pressure}
 \lim_{R\to\infty}p_R(\alpha,h)
 =\max_{0\le s\le r}\{hs+\alpha s^2/2-f(s)\}.
\end{equation}
The convergence also holds along convergent fields.  The limit has a corner
at a two-contact field, including when the first moment diverges.  That
corner alone does not imply a finite-$R$ derivative gap.

Return to a finite first moment and either scaling used above.  Suppose that
the limiting contact set $M$ is finite.  For consecutive contacts
$a_-<a_+$ put $s_0=(a_-+a_+)/2$.  Along the chosen sequence write
$P_j(x)=p_{R_j}(\alpha_j,A_jx)/A_j$.  Minimize $P_j(x)-s_0x$ on
$[t-1,t+1]$.  The limiting function has its unique minimum at $t$: the two
contact lines give excess at least $(a_+-a_-)|x-t|/2$.  Pressure convergence
along convergent fields and compactness force every minimizer $x_j$ to tend
to $t$.  Eventually it is interior, and convexity gives
\[
 P_j'(x_j-)\le s_0\le P_j'(x_j+).
\]
These are the original density derivatives at $h_j=A_jx_j$.  They are
densities of deterministic-average optimizers.
By \eqref{eq:particle-exclusion}, the lower derivative is at most
$a_-+o(1)$ and the upper derivative is at least $a_+-o(1)$.  Both midpoint
inequalities are eventually strict.  Monotonicity of one-sided derivatives
makes the crossing field unique for this midpoint.  Different gaps can share
a jump.  If there are exactly two contacts, the two derivatives converge to
$a_-$ and $a_+$ respectively.

The thermodynamic results give translation-ergodic Gibbs realizations of
these endpoint densities.  The physical canonical free energy is
$h_js-p_{R_j}(\alpha_j,h_j)$ throughout the subgradient interval, because
$h_j$ attains the dual supremum there.  For fixed strength, a sequence of
failures at arbitrarily large real ranges would contradict the preceding
argument.  This proves the finite-first-moment direction of
Theorem~\ref{th:criterion}, including its endpoint convergence and affine
interval. Section~\ref{sec:round} proved the divergent-moment assertion.

%% file: diagram.tex
\section{The coexistence line and the cold regime}\label{sec:diagram}

Assume that the first moment is finite throughout this section. We write
\[
 P(h,b)=\max_{0\leq s\leq r}\{hs+bs^2/2-f(s)\},\qquad b>0,
\]
and write \(p_R(b,h)\) for the finite-range pressure. The free energy
\(f\) is that of \(V=v+w\). The results of Sections~\ref{sec:thermo}
and~\ref{sec:particles} apply to every real sequence \(R\to\infty\),
including sequences with varying fields and strengths.

The next proposition describes a coexistence line near a finite contact
set. Its proof uses slopes in both the field and the strength. Pressure
convergence alone does not control secants whose length tends to zero.

\begin{proposition}[Local coexistence lines]\label{prop:diagram-lines}
Suppose that
\(M(\alpha,h_*)=\{a_1<\cdots<a_k\}\), where \(k\geq2\). For every
\(i<k\), put \(m_i=(a_i+a_{i+1})/2\). There are an open interval
\(I\) containing \(\alpha\) and a number \(R_0\) such that, for
every \(R\geq R_0\) and \(b\in I\), exactly one field \(H_{R,i}(b)\)
has
\[
 \partial_h^-p_R(b,H_{R,i}(b))<m_i<
 \partial_h^+p_R(b,H_{R,i}(b)).
\]
The functions \(H_{R,i}\) are Lipschitz on \(I\), with a constant
independent of \(R\). If \(R\to\infty\) and \(b\to\alpha\), then
\[
 \begin{aligned}
 H_{R,i}(b)&\to h_*,\\
 \partial_h^-p_R(b,H_{R,i}(b))&\leq a_i+o(1),\\
 \partial_h^+p_R(b,H_{R,i}(b))&\geq a_{i+1}-o(1).
 \end{aligned}
\]
Different midpoints can determine the same jump. Every translation-ergodic
equilibrium density at parameters \((R,b,h)\) approaches \(M(\alpha,h_*)\)
along any sequence \(R\to\infty\), \(b\to\alpha\), \(h\to h_*\).

If \(k=2\), then for every pair of distinct strengths
\(b_1,b_2\to\alpha\) as \(R\to\infty\),
\[
 \frac{H_{R,1}(b_2)-H_{R,1}(b_1)}{b_2-b_1}
 \longrightarrow -\frac{a_1+a_2}{2}.
\]
If \(k=3\), there are \((h_R,b_R)\to(h_*,\alpha)\) such that, for
every sufficiently large real \(R\), three translation-ergodic Gibbs
states at \((R,b_R,h_R)\) have respective densities tending to
\(a_1,a_2,a_3\).
\end{proposition}

\begin{proof}
We first control joint slopes of grid-ergodic optimizers. For an optimizer
on the grid of side \(R\), let \(s\) be its density and let \(Y\) be
the mean, per unit physical volume, of the unordered-pair sum with kernel
\(R^{-d}J((x-y)/R)\). Its vector \((s,Y)\) supports the joint pressure
as a function of \((h,b)\). Packing bounds both coordinates uniformly for
\(R\geq1\), so the pressures are uniformly Lipschitz on bounded parameter
sets. At fixed \(R\), both coordinates are expectations of bounded local
observables: assign half of each pair to each endpoint. Thus the optimizer
compactness of Section~\ref{sec:thermo} applies to both coordinates.

We claim that, along \(R\to\infty\), \((h,b)\to(h_*,\alpha)\),
every such optimizer has slope approaching the finite set
\begin{equation}\label{eq:diagram-slopes}
 \{(a_c,a_c^2/2):1\leq c\leq k\}.
\end{equation}
Indeed, the density exclusion in Section~\ref{sec:particles} puts every
subsequential density limit at some \(a_c\). In the score decomposition
there, use the bounded-strength normalization. The score supremum and
both residual norms tend to zero. The nonnegative site cost \(e_0\)
therefore satisfies \(E e_0=o(1)\). Grid ergodicity gives deterministic
spatial density, and the separation estimate gives
\(\operatorname{Var}u_0=o(1)\), where \(u_0\) is the normalized site
count. For the step density \(s_R\) on the rescaled site \(Q_0\), the
one-site variance estimate gives
\[
 E\int_{Q_0}(s_R(y)-a_c)^2\,dy
 \leq C E e_0+\operatorname{Var}u_0+(s-a_c)^2=o(1).
\]
The spreading identity for the attraction has error \(o(1)\). Its
subtracted gradient term is bounded by \(E e_0/b\), and \(b\) stays
bounded away from zero. Hence
\(Y=\tfrac12 E\int_{Q_0}s_R^2+o(1)\to a_c^2/2\), proving
\eqref{eq:diagram-slopes}. This conclusion need not hold for a mixture
of optimizers.

Fix \(i<k\), and set \(m=m_i\) and \(g=(a_{i+1}-a_i)/4\).
There is a fixed rectangle about \((h_*,\alpha)\) on which, for all
large \(R\), both one-sided field derivatives remain at distance at
least \(g\) from \(m\). Otherwise a sequence of violating points
would approach \((h_*,\alpha)\). Section~\ref{sec:thermo} realizes
each extreme derivative by a grid-ergodic optimizer, contradicting
\eqref{eq:diagram-slopes}.

Choose a closed field interval about \(h_*\) inside that rectangle.
The two contact lines show that
\[
 P(h,\alpha)-mh\geq P(h_*,\alpha)-mh_*+2g|h-h_*|.
\]
Pressure convergence preserves the strict endpoint comparison at strength
\(\alpha\) for large \(R\). Uniform Lipschitz continuity preserves it
on a fixed smaller strength interval \(I\). For each \(b\in I\),
minimize \(p_R(b,h)-mh\) on the field interval. A minimizer is interior.
Its one-sided derivatives bracket zero, and their distances from zero are
at least \(g\). Convexity makes it the unique global minimizer and the
only jump strictly crossing \(m\). Denote it by \(H_{R,i}(b)\).
The limiting bound and convergence along converging parameters imply
\(H_{R,i}(b)\to h_*\) whenever \(R\to\infty\) and
\(b\to\alpha\). The slope-set result gives the two stated endpoint
bounds. Section~\ref{sec:particles} gives the stated exclusion for all
translation-ergodic equilibrium densities, including laws that are not
grid ergodic.

For the Lipschitz bound, take \(b_1<b_2\) in \(I\), and choose a
grid-ergodic endpoint optimizer at each crossing. Write its joint slope
as \((s_j,Y_j)\), and set
\(q=(H_{R,i}(b_2)-H_{R,i}(b_1))/(b_2-b_1)\). Adding the two
supporting inequalities gives
\[
 (s_2-s_1)q+Y_2-Y_1\geq0.
\]
Choose the low endpoint at \(b_1\) and the high endpoint at \(b_2\)
for a lower bound on \(q\). Reverse the choices for an upper bound.
Both denominators have absolute value at least \(2g\), and the \(Y_j\)
are uniformly bounded. This proves uniform Lipschitz continuity. When
\(k=2\) and both strengths tend to \(\alpha\), the two bounds tend to
\(-(a_1+a_2)/2\) by \eqref{eq:diagram-slopes}. No pressure error is
divided by \(b_2-b_1\).

For three contacts, put \(v_c=(a_c,a_c^2/2)\) and let \(v_*\) be
their barycenter. The three points form a nondegenerate triangle. Minimize
\(p_R(b,h)-(h,b)\cdot v_*\) over a fixed closed disk about
\((h_*,\alpha)\) contained in \(b>0\). The limiting objective exceeds
its value at the center by at least
\[
 \max_c ((h,b)-(h_*,\alpha))\cdot(v_c-v_*)
 \geq c_0 |(h,b)-(h_*,\alpha)|
\]
for some \(c_0>0\), because the triangle contains a ball about its
barycenter. Pressure convergence along converging parameters places every
minimizer \((h_R,b_R)\) in the disk interior for large \(R\), and
\((h_R,b_R)\to(h_*,\alpha)\).

For each vertex choose a normal \(d_c\) to its opposite edge, pointing
toward that vertex. Then \(d_c\cdot v_*\) strictly exceeds the common
scalar product at the other two vertices. At fixed \(R\), choose an
optimizer at \((h_R,b_R)+t d_c\), with slope \(v(t)\). Minimality at
\((h_R,b_R)\) and the supporting inequality give
\[
 d_c\cdot v(t)\geq
 \frac{p_R(b_R+t d_{c,2},h_R+t d_{c,1})-p_R(b_R,h_R)}{t}
 \geq d_c\cdot v_*.
\]
Send \(t\downarrow0\) at fixed \(R\). Optimizer
compactness gives an optimizer at \((h_R,b_R)\) with the same inequality.
Maximizing \(d_c\cdot v\) over the compact optimizer set gives a
nonempty compact face. The determining-event construction of
Section~\ref{sec:thermo} gives a grid-ergodic optimizer in this face.
By \eqref{eq:diagram-slopes}, its slope tends to \(v_c\), since the
other vertices violate the scalar-product inequality. Offset averaging
gives a translation-ergodic Gibbs state with the same density. The three
densities are distinct for all sufficiently large \(R\).
\end{proof}

\begin{proposition}[Strict gaps and extreme contacts]\label{prop:diagram-gaps}
For fixed \(v,w,J\), at most countably many positive strengths admit a
supporting line with three or more contacts for
\(G_b(s)=f(s)-bs^2/2\). At every other positive strength, every strict
gap of the lower convex envelope of \(G_b\) persists as a jump for all
sufficiently large \(R\). The jump field tends to the slope of the
supporting line. The two densities tend to the endpoints of the gap.
The range threshold can depend on the gap.

Suppose that \(M(\alpha,h_*)\), finite or infinite, has distinct
extremes \(a_-<a_+\). There are strengths \(b_R\to\alpha\) and jump
fields \(h_R\to h_*\), defined for every sufficiently large real \(R\),
such that
\[
 \partial_h^-p_R(b_R,h_R)\to a_-,\qquad
 \partial_h^+p_R(b_R,h_R)\to a_+.
\]
The two derivatives are realized by translation-ergodic Gibbs states.
\end{proposition}

\begin{proof}
The countability argument in Section~\ref{sec:thermo} uses the joint
pressure \(P\). Three distinct contacts give a triangle with nonempty
interior among its supporting slopes \((s,s^2/2)\). Triangles at
distinct parameter points have disjoint interiors: a common supporting
slope would force equality in both supporting inequalities and hence lie
on a line. Each triangle contains a rational point, so there are at most
countably many such parameter points, and therefore at most countably many
such strengths.

Let \(G=G_\alpha\), and take a point \(m\) where \(G\) strictly
exceeds its lower convex envelope. This point lies in the interior of
the effective density interval. Outside its closure, affine minorants
with arbitrarily steep slope make the envelope infinite. At either
endpoint, lower semicontinuity bounds \(G\) below by any value smaller
than its endpoint value in a one-sided neighborhood. An affine line that
starts at that smaller value and decreases sufficiently steeply lies
below \(G\) everywhere. The same argument handles an infinite endpoint
value.

Finite points on both sides of \(m\) make \(P(h,\alpha)-hm\)
grow at both ends. At a minimizing field, the extreme maximizing
densities bracket \(m\), by the difference-quotient argument of
Section~\ref{sec:thermo}. The line \(s\mapsto hs-P(h,\alpha)\) lies
below \(G\) and meets it at those contacts. Since \(m\) is a strict
gap point, it is not a contact. Convexity makes the envelope equal to
that line between the two contacts. Outside the countable exceptional
set, exactly two contacts occur. The two-contact persistence result of
Section~\ref{sec:particles} then gives a jump whose endpoints converge
to these contacts. Thus the entire strict gap persists.

For the final assertion, put \(m=(a_-+a_+)/2\). If \(b>\alpha\),
no density strictly between \(a_-\) and \(a_+\) maximizes at any
field. Indeed, the old objective is at most its common endpoint value.
The change of field contributes an affine function, while
\((b-\alpha)s^2/2\) lies strictly below its endpoint chord. Hence the
new objective lies strictly below the chord of its own endpoint values.

Choose \(b_j\downarrow\alpha\) outside the countable exceptional set.
Minimize \(P(h,b_j)-hm\) on \([h_*-1,h_*+1]\). The two old contact
lines give a strict linear increase away from \(h_*\), so the minimizers
converge to \(h_*\) and are eventually interior. Their extreme contacts
bracket \(m\). The chord argument puts them outside the open interval
\((a_-,a_+)\), and the exceptional-set choice leaves exactly two.
Lower semicontinuity of \(f\) makes every subsequential limit of these
contacts an old contact. Thus they converge to \(a_-\) and \(a_+\).

Apply the two-contact persistence result at each fixed pair. Choose
increasing thresholds \(R_j\to\infty\) so that, for every \(R\geq R_j\),
the jump field and both endpoint densities differ from their values at
the \(j\)th pair by less than \(1/j\). Use \(b_j\) and its jump on
\([R_j,R_{j+1})\). This gives the stated limits at a single jump for
every sufficiently large real \(R\). The construction does not assert
the same conclusion at the unchanged strength when there are more than
two contacts.
\end{proof}

\begin{proposition}[Uniform cold regime]\label{prop:diagram-cold}
Assume in addition that \(v\) is finite almost everywhere outside the
core. For every \(\varepsilon>0\), there are \(A,L<\infty\) such
that, for all \(\alpha\geq A\) and \(R\geq L\), a jump field \(h\)
satisfies
\[
 \left|\frac h\alpha+\frac r2\right|<\varepsilon,\qquad
 \partial_h^-p_R(\alpha,h)<\varepsilon,\qquad
 \partial_h^+p_R(\alpha,h)>r-\varepsilon.
\]
The endpoint densities are realized by translation-ergodic Gibbs states.
\end{proposition}

\begin{proof}
Take any joint sequence \(R,\alpha\to\infty\), with the dimensionless
reference \(V\) fixed. The cold normalization and midpoint-crossing
argument of Section~\ref{sec:particles} use the limiting objective
\(s(s-r)/2\), whose only maximizers on \([0,r]\) are \(0\) and \(r\).
They give a jump with \(h/\alpha\to-r/2\) and endpoint densities
tending to \(0\) and \(r\). If simultaneous thresholds failed for a
fixed tolerance, there would be counterexamples with both parameters at
least \(j\) for each integer \(j\), contradicting this sequence result.
The Gibbs realizations follow from Section~\ref{sec:thermo}.
\end{proof}

For a pure hard core with a physical square well of fixed depth \(u>0\),
take \(J=\mathbf 1_{\mathbb B_1}/|\mathbb B_1|\) and
\(\alpha=\beta u|\mathbb B_1|R^d\), where \(\beta\) is inverse
temperature. The dimensionless attraction is exactly \(-\beta u\)
inside radius \(R\), and the infinite core is unchanged. Fix a tolerance
below \(r/3\). For every fixed \(R\) above the range threshold and the
core diameter, every \(\beta\geq A/(u|\mathbb B_1|R^d)\) satisfies
the strength threshold and gives a jump at an appropriate field. This
does not assert convergence to exact packing density as \(\beta\to\infty\)
at one fixed radius.